\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Exponential decay of correlations in the ordered phase of the Blume-Capel model},pdfauthor={Yan Ru Pei},pdfkeywords={Blume-Capel model, dilute random-cluster model, truncated correlations, exponential mixing, two-sheet Ising representation, coupling from the past}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\G}{\mathbb G}
\newcommand{\bc}{\beta_{\mathrm c}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\lra}{\longleftrightarrow}
\newcommand{\nlra}{\mathrel{\not\longleftrightarrow}}
\newcommand{\dl}{\delta_{\mathrm{lift}}}
\newcommand{\Rl}{\mathcal R}
\newcommand{\cO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\newcommand{\bb}{\mathsf b}
\newcommand{\hB}{\widehat B}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Exponential decay of correlations in the ordered phase\\ of the Blume--Capel model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 9, 2026}
\begin{document}
\maketitle
\begin{abstract}
Consider the nearest-neighbour Blume--Capel model on \(\Z^d\), \(d\ge3\), at zero magnetic field, with Gibbs weight proportional to \(\exp(\beta\sum\sigma_x\sigma_y+\Delta\sum\sigma_x^2)\). We prove that the truncated two-point function of the plus state decays exponentially on an open set \(\cO\) of parameters that contains the part \(\{\Delta\ge-\log2,\ \beta>\bc(\Delta)\}\) of the ordered phase. At every point of \(\cO\) the inverse temperature is supercritical, the infinite-volume dilute random-cluster measure is unique, and it mixes exponentially fast between a box and the exterior of its double, as conjectured by Gunaratnam, Krachun, Panagiotis, Panis and Severo. In particular, for every \(\beta>\bc(-\log2)\) the same conclusions hold for all \(\Delta\) in an interval below \(-\log2\), where the two-sheet Ising representation of Gunaratnam, Krachun and Panagiotis is no longer ferromagnetic. For \(\Delta\ge-\log2\) we combine that representation with the local uniqueness theorem of Gunaratnam, Krachun, Panagiotis, Panis and Severo, adapt the argument of Duminil-Copin, Goswami and Raoufi for the Ising model to the two-sheet graph, and upgrade the resulting rate to an exponential one by a space--time coupling argument after Harel and Spinka and after Ott. To go below \(-\log2\) we use a heat-bath dynamics for the dilute random-cluster model that updates a vertex together with its incident edges. Unlike single-site updates, this dynamics is monotone. Exponential decay then follows from a finite-size criterion on space--time tiles whose failure probability depends continuously on the parameters. An ancillary script checks the monotonicity of the block law in exact arithmetic.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The model and the main result}

The Blume--Capel model \cite{blume,capel} assigns to every site \(x\in\Z^d\) a spin \(\sigma_x\in\{-1,0,1\}\). For a finite \(\Lambda\subset\Z^d\) and a boundary condition \(\xi\in\{-1,0,1\}^{\Z^d}\), the Gibbs measure on \(\Lambda\) gives a configuration \(\sigma\) equal to \(\xi\) off \(\Lambda\) a weight proportional to
\begin{equation}\label{eq:BC}
\exp\Big(\beta\sum_{xy}\sigma_x\sigma_y+\Delta\sum_{x\in\Lambda}\sigma_x^2\Big),
\end{equation}
where the first sum runs over the nearest-neighbour edges with at least one endpoint in \(\Lambda\), \(\beta>0\) is the inverse temperature and \(\Delta\in\R\) is the reduced crystal field. We write \(\langle\cdot\rangle^\xi_{\Lambda,\beta,\Delta}\) for its expectation, \(\langle\cdot\rangle^+_{\beta,\Delta}\) for the plus state, the limit of the measures with \(\xi\equiv+1\) on growing boxes, and \(\langle\cdot\rangle^0_{\beta,\Delta}\) for the free state (\(\xi\equiv0\)). The critical inverse temperature is
\begin{equation}\label{eq:betac}
\bc(\Delta)=\inf\{\beta>0:\langle\sigma_0\rangle^+_{\beta,\Delta}>0\}
\end{equation}
\cite[Definition~3.2, p.~17]{gkp}. Gunaratnam, Krachun and Panagiotis proved that \(\bc(\Delta)\in(0,\infty)\) and that \(\Delta\mapsto\bc(\Delta)\) is continuous and decreasing \cite[Theorem~1.1, p.~3]{gkp}, and the author proved that it is strictly decreasing with locally Lipschitz two-sided slope bounds \cite[Theorem~1]{pei-cc}. We write \(\langle\sigma_0;\sigma_x\rangle^+_{\beta,\Delta}=\langle\sigma_0\sigma_x\rangle^+_{\beta,\Delta}-\langle\sigma_0\rangle^+_{\beta,\Delta}\langle\sigma_x\rangle^+_{\beta,\Delta}\) and \(\|\cdot\|_\infty\) for the \(\ell^\infty\) norm.

The \emph{dilute random-cluster model} (DRCM) of Graham and Grimmett \cite{gg}, in the form used by Gunaratnam, Krachun and Panagiotis \cite[Definition~2.1, p.~7]{gkp}, is a random pair \(\theta=(\psi,\omega)\) of an occupancy field \(\psi\in\{0,1\}^{\Z^d}\) and a bond field \(\omega\in\{0,1\}^{E(\Z^d)}\); it is recalled in Section~\ref{sec:setting}. Its parameters are \(p=1-e^{-2\beta}\) and \(a=e^{\Delta}/(1+e^{\Delta})\), and \(\varphi^0,\varphi^1\) denote its free and wired infinite-volume measures \cite[Proposition~3.1, p.~17]{gkp}. For \(\Lambda\subset\Z^d\), let \(\sigma(\Lambda)\) be the \(\sigma\)-algebra generated by \(\psi_x\), \(x\in\Lambda\), and by \(\omega_e\) for the edges \(e\) with at least one endpoint in \(\Lambda\), as in \cite[Conjecture~2, p.~7]{gkpps}. Write \(B_n(u)=u+[-n,n]^d\cap\Z^d\) and \(B_n=B_n(0)\). Our main result is the following.

\begin{theorem}\label{thm:main}
Let \(d\ge3\). There is an open set \(\cO\subset(0,\infty)\times\R\) containing
\[
\Rl=\{(\beta,\Delta):\ \Delta\ge-\log 2,\ \beta>\bc(\Delta)\}
\]
such that for every \((\beta,\Delta)\in\cO\) the following hold.
\begin{enumerate}
\item[(i)] \(\beta>\bc(\Delta)\).
\item[(ii)] There are \(c,C>0\) such that for every \(x\in\Z^d\),
\[
0\le\langle\sigma_0\sigma_x\rangle^+_{\beta,\Delta}-\langle\sigma_0\rangle^+_{\beta,\Delta}\langle\sigma_x\rangle^+_{\beta,\Delta}\le C e^{-c\|x\|_\infty}.
\]
\item[(iii)] \(\varphi^0=\varphi^1=:\varphi\), every infinite-volume DRCM measure at these parameters equals \(\varphi\), and there is \(c>0\) such that for every \(n\ge1\)
\[
\sup_{A\in\sigma(B_n),\ B\in\sigma(\Z^d\setminus B_{2n})}\big|\varphi[A\cap B]-\varphi[A]\varphi[B]\big|\le e^{-cn}.
\]
\end{enumerate}
The constants depend on \(d,\beta,\Delta\).
\end{theorem}

\begin{corollary}\label{cor:strip}
Let \(d\ge3\). For every \(\beta>\bc(-\log2)\) there is \(\varepsilon(\beta)>0\) such that conclusions (i)--(iii) of Theorem~\ref{thm:main} hold at \((\beta,\Delta)\) for every \(\Delta\in(-\log2-\varepsilon(\beta),-\log2]\).
\end{corollary}

\begin{proof}
\((\beta,-\log2)\in\Rl\subset\cO\), and \(\cO\) is open.
\end{proof}

\begin{remark}\label{rem:thin}
The interval in Corollary~\ref{cor:strip} must shrink as \(\beta\downarrow\bc(-\log 2)\). Indeed, by \cite[Theorem~1]{pei-cc} applied on a compact interval \(I\) containing \(-\log2\) in its interior, there is \(c_I>0\) with \(\bc(\Delta)\ge\bc(-\log2)+c_I(-\log2-\Delta)\) for \(\Delta\in I\) below \(-\log 2\). Since every point of \(\cO\) has \(\beta>\bc(\Delta)\), the largest admissible \(\varepsilon(\beta)\) is at most \((\beta-\bc(-\log2))/c_I\) once \(-\log2-(\beta-\bc(-\log2))/c_I\in I\).
\end{remark}

\subsection{Context and what is new}

Exponential decay of truncated correlations throughout the ordered phase is a basic structural property that is known for very few models in dimension \(d\ge3\). For the nearest-neighbour Ising model it was proved by Duminil-Copin, Goswami and Raoufi \cite[Theorem~1.1, p.~2]{dgr}, who derived it from exponential mixing of the FK-Ising measure \cite[Theorem~1.3, p.~4]{dgr}. The heart of their proof is a bound on the influence of the boundary condition on a single edge that is smaller than any inverse power \cite[Proposition~1.5, p.~5]{dgr}; it combines random currents with FK-Ising and Pisztora's coarse graining \cite{pisztora}, using Bodineau's slab percolation theorem \cite{bodineau}.

For the Blume--Capel model, Gunaratnam, Krachun and Panagiotis \cite{gkp} proved exponential decay of the plus-state truncated two-point function in \(d=2\) at every \(\beta\neq\bc(\Delta)\) \cite[Theorem~1.4 (OffCrit), p.~4]{gkp}, and in every dimension in the subcritical regime \(\beta<\bc(\Delta)\) \cite[Theorem~1.5, p.~5]{gkp}. In the ordered phase in \(d\ge3\), the results we are aware of are perturbative, at sufficiently large \(\beta\), and come from low-temperature expansions (see e.g.~\cite{blp}). Gunaratnam, Krachun, Panagiotis, Panis and Severo \cite{gkpps} recently proved that the random-cluster representation of a large class of real-valued spin models, including the Blume--Capel model at every \(\Delta\), is well behaved in the whole supercritical regime: local uniqueness of macroscopic clusters holds with probability tending to one, uniformly in the boundary conditions \cite[Theorem~1.5, p.~4]{gkpps}. The analogous statement for the \(\varphi^4\) model is \cite{gpps-phi4}. They conjectured exponential mixing of the joint occupancy and bond law throughout the supercritical regime \cite[Conjecture~2, (1.13), p.~7]{gkpps}, noted that such a non-perturbative result was known only for the Ising model \cite[p.~7]{gkpps}, and showed how it would imply exponential decay of truncated correlations together with the finite-cluster bound (1.14) of \cite{gkpps}. They also announced a streamlined treatment of their result in the Blume--Capel case \cite{gkpps-bc}. For the Ising model, supercritical sharpness for double random currents gives another route to mixing \cite{gpps-dc}.

Theorem~\ref{thm:main} establishes exponential decay and Conjecture~2 of \cite{gkpps} for the Blume--Capel model in \(d\ge3\) on the open set \(\cO\). To our knowledge it is the first non-perturbative result of this type for the Blume--Capel model in \(d\ge3\). It has two layers.

\emph{The lift region.} For \(\Delta\ge-\log2\) the Blume--Capel model is the projection of a ferromagnetic Ising model on two sheets \(\Z^d\times\{0,1\}\), with all four couplings \(\beta/4\) between the fibres over neighbouring sites and the coupling \((\Delta+\log2)/2\) inside a fibre \cite[Lemma~4.1 and Remark~4.2, pp.~21--22]{gkp}. On this two-sheet graph we prove exponential decay of the plus-state truncated correlations (Theorem~\ref{thm:lift}). We use the local uniqueness theorem of \cite{gkpps} to obtain slab percolation of the lifted FK model, and then adapt the argument of \cite{dgr} to the two-sheet graph. The adaptation needs a new geometric construction for the current surgery (twin lanes, Lemma~\ref{lem:twin}) and an explicit shell coupling for the parity comparison (Lemma~\ref{lem:parity}). In place of the final block coupling of \cite[Section~3.2]{dgr} we use the coupling recurrence of Harel and Spinka \cite[Section~5]{hs} and a space--time decoupling argument in the spirit of Ott \cite[Section~4]{ott}. This turns the superpolynomial single-edge estimate into an exponential one.

\emph{Below the lift threshold.} For \(\Delta<-\log2\) the two-sheet Ising model is antiferromagnetic inside each fibre and none of the above tools apply. We show that the set of parameters where a certain finite-size criterion holds is open and contains \(\Rl\). The criterion asks that a space--time tile of a Glauber-type dynamics for the DRCM be ``good'' with high probability. Single-site heat-bath dynamics for the DRCM is not monotone (Remark~\ref{rem:single}), so we update a vertex together with its \(2d\) incident edges. This block dynamics is monotone, and it admits a censoring bound and a local determination property. The bad-tile probability at a fixed scale is a continuous function of the parameters, and below a threshold it forces exponential decay, uniqueness, mixing and percolation. The geometric input in the tiles comes from \cite[Theorem~1.5]{gkpps} at the parameters themselves, not from the lift.

\subsection{Organization}

Section~\ref{sec:setting} fixes notation and collects the cited inputs. Section~\ref{sec:architecture} states the three main statements and proves Theorem~\ref{thm:main} from them. Section~\ref{sec:lift} proves the lift-layer theorem. Sections~\ref{sec:block} and~\ref{sec:criterion} construct the block dynamics and prove the tile criterion. Section~\ref{sec:geometry} contains the coarse-graining estimates for the DRCM. Appendix~\ref{app:check} describes the ancillary exact check. Constants \(c,C\) may change from line to line and depend only on \(d,\beta,\Delta\) unless stated otherwise.

\section{Setting and cited inputs}\label{sec:setting}

\subsection{Notation}

For \(\Lambda\subset\Z^d\), \(\partial\Lambda=\{y\notin\Lambda:\ y\sim x\text{ for some }x\in\Lambda\}\) is the exterior vertex boundary and \(\bar\Lambda=\Lambda\cup\partial\Lambda\). \(E(\Lambda)\) is the set of edges with both endpoints in \(\Lambda\), and \(E_\Lambda\) the set of edges with at least one endpoint in \(\Lambda\). The \emph{coordinates} of a region are \(D_\Lambda=\Lambda\cup E_\Lambda\): the occupancy variables of \(\Lambda\) and the bond variables of \(E_\Lambda\). A path is a sequence of vertices in which consecutive vertices are neighbours; it is open if all its edges are open. Its diameter is its \(\ell^\infty\) diameter. For \(A,B\subset\Z^d\), \(A\lra B\) means that some vertex of \(A\) is joined to some vertex of \(B\) by an open path. The \emph{central coordinates} of \(B_n(u)\) are \(\psi_u\) and \(\omega_e\) for the \(2d\) edges \(e\ni u\). Two sites of \(\Z^d\) are \(*\)-adjacent if they differ by at most one in every coordinate.

\subsection{The dilute random-cluster model}

Fix \(\beta>0\), \(\Delta\in\R\), and set
\[
p=1-e^{-2\beta},\qquad r=\sqrt{1-p}=e^{-\beta},\qquad q=\frac{p}{1-p}=e^{2\beta}-1,\qquad w=\frac{a}{1-a}=e^{\Delta}.
\]
A configuration \(\theta=(\psi,\omega)\in\{0,1\}^{\Z^d}\times\{0,1\}^{E(\Z^d)}\) is \emph{compatible} if \(\omega_{xy}\le\psi_x\psi_y\) for every edge; \(\Theta\) is the set of compatible configurations, ordered coordinatewise. For finite \(\Lambda\) and \(\xi\in\Theta\), the DRCM on \(\Lambda\) with boundary condition \(\xi\) is the measure on configurations equal to \(\xi\) off \(D_\Lambda\) given by \cite[Definition~2.1, (2.1), p.~7]{gkp}
\begin{equation}\label{eq:drcm}
\varphi^\xi_\Lambda[\theta]\ \propto\ r^{|E_{\psi,\Lambda}|}\,2^{k(\theta,\Lambda)}\prod_{x\in\Lambda}w^{\psi_x}\prod_{e\in E_{\psi,\Lambda}}q^{\omega_e},
\end{equation}
where \(E_{\psi,\Lambda}\) is the set of edges of \(E_\Lambda\) with both endpoints occupied and \(k(\theta,\Lambda)\) is the number of connected components of the graph \((\{x:\psi_x=1\},\{e:\omega_e=1\})\) that intersect \(\bar\Lambda\). Gunaratnam, Krachun and Panagiotis print the closure \(\bar\Lambda\) in this count \cite[p.~7]{gkp}. The measures \(\varphi^0_\Lambda\) and \(\varphi^1_\Lambda\) are those with \(\xi\) all closed and all open \cite[Definition~2.4, p.~7]{gkp}. We use the following properties, each as stated in \cite{gkp} for \(p,a\in(0,1)\).
\begin{itemize}
\item \emph{Domain Markov property} \cite[Proposition~2.9, (2.5), p.~9]{gkp}: for finite \(\Lambda'\subset\Lambda\), conditionally on the configuration on \(D_\Lambda\setminus D_{\Lambda'}\), the law of the configuration on \(D_{\Lambda'}\) is \(\varphi^{\xi\cup\xi'}_{\Lambda'}\), where \(\xi\cup\xi'\) is the induced boundary condition.
\item \emph{Finite energy} \cite[Proposition~2.10, p.~10]{gkp}: every single-vertex and single-edge conditional probability lies in \((0,1)\) whenever the configuration allows both values.
\item \emph{Edwards--Sokal coupling} \cite[Proposition~2.11 and the conditional description (i)--(iii), pp.~11--12]{gkp}: on the box \(B_n\), the free and wired DRCM are the \((\psi,\omega)\)-marginals of couplings with the Blume--Capel measures with zero and plus boundary conditions, in which \(\psi_x=\sigma_x^2\) and, given \(\sigma\), the bonds are independent and \(\omega_{xy}=1\) with probability \(p\) if \(\sigma_x=\sigma_y\neq0\) and \(0\) otherwise. In particular \cite[Corollary~2.13, (2.11)--(2.13), p.~12]{gkp},
\begin{equation}\label{eq:ES}
\begin{gathered}
\langle\sigma_x\rangle^+_{B_n,\beta,\Delta}=\varphi^1_{B_n}[x\lra\partial B_n],\\
\langle\sigma_x\sigma_y\rangle^+_{B_n,\beta,\Delta}=\varphi^1_{B_n}[x\lra y],\qquad
\langle\sigma_x\sigma_y\rangle^0_{B_n,\beta,\Delta}=\varphi^0_{B_n}[x\lra y].
\end{gathered}
\end{equation}
\item \emph{FKG inequality} \cite[Proposition~2.15, (2.15), p.~13]{gkp} for increasing events measurable with respect to \(D_\Lambda\).
\item \emph{Monotonicity} \cite[Proposition~2.16, p.~13]{gkp}: \(\varphi^\xi_{\Lambda,p,a}\preceq\varphi^{\xi'}_{\Lambda,p',a'}\) whenever \(a\le a'\), \(p\le p'\), \(\xi\le\xi'\).
\item \emph{Domain monotonicity} \cite[Proposition~2.22, (2.19), p.~16]{gkp}: if \(\Lambda'\subset\Lambda\) and \(A\) is increasing and measurable with respect to \(D_{\Lambda'}\), then \(\varphi^1_\Lambda[A]\le\varphi^1_{\Lambda'}[A]\) and \(\varphi^0_{\Lambda'}[A]\le\varphi^0_{\Lambda}[A]\).
\item \emph{Infinite volume} \cite[Proposition~3.1, p.~17]{gkp}: the weak limits \(\varphi^1\) and \(\varphi^0\) of \(\varphi^1_\Lambda\), \(\varphi^0_\Lambda\) as \(\Lambda\Uparrow\Z^d\) exist, satisfy the Gibbs property \(\varphi[A\mid\mathcal F_{\Lambda^c}](\lambda)=\varphi^\lambda_\Lambda[A]\) for \(A\in\mathcal F_\Lambda\), and are invariant under the automorphisms of \(\Z^d\).
\end{itemize}
An \emph{infinite-volume DRCM measure} is a probability measure on \(\Theta\) that either satisfies this Gibbs property or is a weak limit of measures \(\varphi^{\xi_k}_{\Lambda_k}\) with \(\Lambda_k\Uparrow\Z^d\). The plus state is the limit of \(\langle\cdot\rangle^+_{B_n,\beta,\Delta}\) \cite[p.~2]{gkp}. We define the \emph{central gap}
\begin{equation}\label{eq:delta}
\delta(n)=\max_{c}\big(\varphi^1_{B_n}[c]-\varphi^0_{B_n}[c]\big)\ge0,
\end{equation}
the maximum over the central coordinates \(c\) of \(B_n\), where \(\varphi[c]\) is the probability that \(c\) equals \(1\).

\subsection{Random-cluster measures of real-valued spin models and local uniqueness}

For the Blume--Capel single-site measure \(\rho=e^{\Delta}\delta_{-1}+\delta_0+e^{\Delta}\delta_1\) \cite[Example~1.4, (1.4), p.~3]{gkpps}, the random-cluster measure \(\Psi^{(\xi,b)}_{\Lambda,\beta}\) of \cite[Definition~2.13, (2.21), p.~14]{gkpps} with zero field has amplitudes \(\mathsf a_x=|\tau_x|\in\{0,1\}\), a factor \(\sqrt{1-p}=r\) for every edge with both endpoints occupied, a factor \(e^{\Delta}=w\) for every occupied site of \(\Lambda\), a factor \(q\) for every open edge, and a factor \(2\) for every cluster of the occupied part of \(\bar\Lambda\) after identifying the boundary vertices in each class of the partition \(\xi\). This is \eqref{eq:drcm} with \(\psi=\mathsf a\), the boundary occupancy \(b\) and the partition induced on \(\partial\Lambda\) by the exterior configuration. Hence every boundary condition of \cite{gkp} is one of the boundary conditions \(\#=(\xi,b)\) of \cite{gkpps}, and the inverse temperature \(\bc\) of \cite[(1.7), p.~4]{gkpps} coincides with \eqref{eq:betac}. For \(L\ge1\), the event \(U(L)\) is defined in \cite[p.~4]{gkpps} for \(\omega\in\{0,1\}^{E(\Lambda_{8L})}\), \(\Lambda_n=B_n\): there exists at least one cluster of \(\omega\) crossing the annulus \(\Lambda_{8L}\setminus\Lambda_L\), and any two paths in \(\omega\) crossing the annulus \(\Lambda_{4L}\setminus\Lambda_{2L}\) are connected in \(\omega\cap(\Lambda_{8L}\setminus\Lambda_L)\).

\begin{theorem}[{\cite[Theorem~1.5, (1.9), p.~4]{gkpps}}]\label{thm:LU}
Fix \(d\ge2\) and an admissible single-site measure \(\rho\). For every \(\beta>\bc\),
\(\lim_{L\to\infty}\inf_{\#}\Psi^{\#}_{\Lambda_{10L},\beta}[U(L)]=1\).
\end{theorem}

The infimum is over all boundary partitions and exterior amplitudes. For the Blume--Capel model we use it in the form \(\lim_{L\to\infty}\inf_\xi\varphi^\xi_{B_{10L}}[U(L)]=1\) for \(\beta>\bc(\Delta)\).

\subsection{The two-sheet Ising model}

Let \(\G\) be the graph with vertex set \(\Z^d\times\{0,1\}\) in which \((x,i)\) and \((y,j)\) are joined, with coupling \(J=\beta/4\), whenever \(x\sim y\), and \((x,0)\), \((x,1)\) are joined with coupling \(K=(\Delta+\log2)/2\); when \(K=0\) these vertical edges are omitted. For a finite base set \(V\), \(\hat V=V\times\{0,1\}\) is the full-fibre set over \(V\). The following is \cite[Lemma~4.1 with the setup of Section~4, p.~21]{gkp}: for every finite subgraph \(G=(V,E)\) of \(\Z^d\) and every \(\xi\in\{-1,0,1\}^{\Z^d}\), the Blume--Capel measure on \(G\) with boundary condition \(\xi\) is the image of the Ising measure on the lifted graph with couplings \(J,K\) and boundary condition \(\ell(\xi)_{(x,i)}=\xi_x\) under the map \((\tau_{x,0},\tau_{x,1})\mapsto\sigma_x=\frac12(\tau_{x,0}+\tau_{x,1})\). The Ising couplings are ferromagnetic exactly when \(\Delta\ge-\log2\) \cite[Remark~4.2, p.~22]{gkp}. Moreover, for every non-empty \(A\subset V\) and any sheet indices \(i_x\), \(\langle\prod_{x\in A}\sigma_x\rangle^\xi_{G,\beta,\Delta}=\langle\prod_{x\in A}\tau_{x,i_x}\rangle^{\mathrm{Ising},\ell(\xi)}\) \cite[Corollary~4.3, p.~22]{gkp}.

\section{Architecture of the proof and proof of Theorem~\ref{thm:main}}\label{sec:architecture}

\subsection{The three main statements}

The first statement is the result on the lift region. For a finite base box \(B\), the lifted FK measures \(\phi^f_{\hB}\) and \(\phi^w_{\hB}\) are the FK measures with cluster weight \(2\) on the edges of \(\G\) with both endpoints in \(\hB\), with edge parameters \(p_J=1-e^{-2J}\) and \(p_K=1-e^{-2K}\), and with free and wired boundary conditions on the vertices of \(\hB\) that have a \(\G\)-neighbour outside \(\hB\) \cite[Chapter~4]{grimmett-rcm}. Every edge of \(\G\) is assigned an \emph{anchor} in \(\Z^d\): a vertical edge to its base site, an inter-fibre edge to the lexicographically smaller endpoint of its base edge. The \emph{lifted central gap} is
\[
\dl(L)=\max_e\big(\phi^w_{\hB_L}[\omega_e]-\phi^f_{\hB_L}[\omega_e]\big),
\]
the maximum over the edges \(e\) of \(\G\) anchored at the origin, of every type present.

\begin{theorem}[lift layer]\label{thm:lift}
Let \(d\ge3\), \(\Delta\ge-\log2\) and \(\beta>\bc(\Delta)\). Then:
\begin{enumerate}
\item[(a)] for every \(a\in(0,1]\) there are \(C_a,c_a>0\) such that, for every \(k\ge1\) and every boundary partition on \(\hB_{2k}\), with probability at least \(1-C_ae^{-c_ak}\) the lifted FK configuration restricted to the edges of \(\hB_k\) has a cluster touching the \(2d\) faces of \(\hB_k\) that contains every open path in \(\hB_k\) of projected diameter at least \(ak\);
\item[(b)] \(\dl(L)\le Ce^{-cL}\) for every \(L\ge1\);
\item[(c)] \(0\le\langle\sigma_0;\sigma_x\rangle^+_{\beta,\Delta}\le Ce^{-c\|x\|_\infty}\) for every \(x\in\Z^d\);
\item[(d)] \(\varphi^0=\varphi^1=:\varphi\), and the mixing bound of Theorem~\ref{thm:main}(iii) holds for \(\varphi\).
\end{enumerate}
\end{theorem}

The second statement is a geometric input valid at every supercritical point, proved in Section~\ref{sec:geometry}. For \(n\ge1\), let \(G_n\) be the event that
\begin{enumerate}
\item[(a)] there is a cluster \(K\) of the configuration restricted to \(E(B_{11n})\) that contains every open path contained in \(B_{10n}\) of diameter at least \(n\), and
\item[(b)] \(B_{2n}\) contains an open path of diameter at least \(n\).
\end{enumerate}

\begin{proposition}[DRCM geometry]\label{prop:geom}
Let \(d\ge2\), \(\Delta\in\R\) and \(\beta>\bc(\Delta)\). There are \(c,C>0\) such that:
\begin{enumerate}
\item[(a)] \(\varphi^\xi_{B_{40n}}[G_n^c]\le Ce^{-cn}\) for every \(n\ge1\) and every boundary condition \(\xi\);
\item[(b)] \(\varphi[0\lra\partial B_n,\ 0\nlra\infty]\le Ce^{-cn}\) for every \(n\ge1\) and every infinite-volume DRCM measure \(\varphi\) at \((\beta,\Delta)\).
\end{enumerate}
\end{proposition}

Part (b) is (1.14) of \cite[p.~7]{gkpps}, which is stated there as a classical consequence of their Theorem~1.5; we derive it from part (a).

The third statement is the tile criterion, proved in Section~\ref{sec:criterion}. For \(L\ge2\), Definition~\ref{def:tile} introduces space--time tiles of a block heat-bath dynamics for the DRCM and the probability \(\varepsilon_L(\beta,\Delta)\) that a tile is bad.

\begin{proposition}[tile criterion]\label{prop:criterion}
Let \(d\ge3\). There is \(\varepsilon_0=\varepsilon_0(d)>0\) such that:
\begin{enumerate}
\item[(a)] for every \(L\ge2\), \((\beta,\Delta)\mapsto\varepsilon_L(\beta,\Delta)\) is continuous on \((0,\infty)\times\R\);
\item[(b)] if \((\beta,\Delta)\in\Rl\), then \(\varepsilon_L(\beta,\Delta)\to0\) as \(L\to\infty\);
\item[(c)] if \(\varepsilon_L(\beta,\Delta)<\varepsilon_0\) for some \(L\ge2\), then at \((\beta,\Delta)\): \(\delta(n)\le Ce^{-cn}\) for all \(n\ge1\); \(\varphi^0=\varphi^1=:\varphi\); for all \(m>n\ge1\) and every boundary condition \(\xi\),
\begin{equation}\label{eq:TV}
\TV\big(\varphi^\xi_{B_m}|_{D_{B_n}},\ \varphi|_{D_{B_n}}\big)\le 2|D_{B_n}|\,\delta(m-n);
\end{equation}
and \(\varphi[0\lra\infty]>0\).
\end{enumerate}
\end{proposition}

\subsection{Uniqueness}

\begin{lemma}\label{lem:sandwich}
If \(\varphi^0=\varphi^1\) at \((p,a)\), then every infinite-volume DRCM measure at \((p,a)\) equals \(\varphi^0\).
\end{lemma}

\begin{proof}
Let \(A\) be an increasing event measurable with respect to \(D_{B_n}\). If \(\varphi\) satisfies the Gibbs property, then for \(N\ge n\), \(\varphi[A]=\int\varphi^\lambda_{B_N}[A]\,d\varphi(\lambda)\) and \(\varphi^0_{B_N}[A]\le\varphi^\lambda_{B_N}[A]\le\varphi^1_{B_N}[A]\) by monotonicity in the boundary condition; letting \(N\to\infty\) gives \(\varphi^0[A]\le\varphi[A]\le\varphi^1[A]\). If \(\varphi=\lim_k\varphi^{\xi_k}_{\Lambda_k}\), the same sandwich holds for each \(k\) and passes to the limit; if the exhaustion is not monotone, sandwich \(\Lambda_k\) between boxes \(B_{N_k}\subseteq\Lambda_k\subseteq B_{M_k}\) with \(N_k\to\infty\) and use monotonicity in the domain \cite[Proposition~2.22]{gkp}. So \(\varphi[A]=\varphi^0[A]\) for every increasing cylinder event. The events \(\{\theta|_{D}\ge\eta\}\), \(D\) finite, are increasing, closed under intersection and generate the cylinder \(\sigma\)-algebra (the indicator of \(\{\theta|_D=\eta\}\) is an alternating sum of such indicators). Hence \(\varphi=\varphi^0\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main}}\label{sec:proofmain}

Let \(\varepsilon_0\) be as in Proposition~\ref{prop:criterion} and define
\[
\cO=\bigcup_{L\ge2}\{(\beta,\Delta)\in(0,\infty)\times\R:\ \varepsilon_L(\beta,\Delta)<\varepsilon_0\}.
\]
Each set in the union is open by Proposition~\ref{prop:criterion}(a), so \(\cO\) is open, and \(\Rl\subset\cO\) by Proposition~\ref{prop:criterion}(b). Fix \((\beta,\Delta)\in\cO\).

\emph{(i).} Since \(\cO\) is open, \((\beta-\eta,\Delta)\in\cO\) for some \(\eta\in(0,\beta)\). By Proposition~\ref{prop:criterion}(c) at \((\beta-\eta,\Delta)\), \(\varphi^1[0\lra\infty]>0\) there. For every \(N\), domain monotonicity gives \(\varphi^1_{B_N}[0\lra\partial B_N]\ge\varphi^1_{B_{N'}}[0\lra\partial B_N]\) for \(N'\ge N\), and letting \(N'\to\infty\), \(\varphi^1_{B_N}[0\lra\partial B_N]\ge\varphi^1[0\lra\partial B_N]\ge\varphi^1[0\lra\infty]\). By \eqref{eq:ES}, \(\langle\sigma_0\rangle^+_{\beta-\eta,\Delta}>0\), so \(\bc(\Delta)\le\beta-\eta<\beta\) by \eqref{eq:betac}.

\emph{(iii).} By Proposition~\ref{prop:criterion}(c), \(\varphi^0=\varphi^1=\varphi\) and \(\delta(n)\le Ce^{-cn}\); uniqueness follows from Lemma~\ref{lem:sandwich}. Let \(A\in\sigma(B_n)\) and \(B\in\sigma(\Z^d\setminus B_{2n})\). Every coordinate generating \(\sigma(B_n)\) lies in \(D_{B_n}\). An edge with an endpoint outside \(B_{2n}\) has both endpoints outside \(B_{2n-1}\), so \(B\) is measurable with respect to the coordinates outside \(D_{B_{2n-1}}\). By the Gibbs property \cite[Proposition~3.1]{gkp} and \eqref{eq:TV} with \(m=2n-1\),
\[
|\varphi[A\cap B]-\varphi[A]\varphi[B]|=\Big|\int_B\big(\varphi^\lambda_{B_{2n-1}}[A]-\varphi[A]\big)\,d\varphi(\lambda)\Big|\le 2|D_{B_n}|\,\delta(n-1)\le Cn^de^{-cn}.
\]
For large \(n\) this is at most \(e^{-c'n}\); for the finitely many remaining \(n\) we use that the left side is at most \(\frac14\) and decrease \(c'\).

\emph{(ii).} The lower bound follows from \eqref{eq:ES} and the FKG inequality: \(\{0\lra x\}\supset\{0\lra\partial B_N\}\cap\{x\lra\partial B_N\}\) under \(\varphi^1_{B_N}\), with wired connections, and we let \(N\to\infty\). For the upper bound let \(\|x\|_\infty\ge4\), \(n=\lfloor\|x\|_\infty/4\rfloor\), \(A_z=\{z\lra\partial B_n(z)\}\) and \(I_z=\{z\lra\infty\}\). For \(N\) large, every open path from \(0\) to \(x\) in \(B_N\) reaches distance \(n\) from both endpoints, so by \eqref{eq:ES} \(\langle\sigma_0\sigma_x\rangle^+_{B_N}\le\varphi^1_{B_N}[A_0\cap A_x]\), and letting \(N\to\infty\), \(\langle\sigma_0\sigma_x\rangle^+\le\varphi[A_0\cap A_x]\). Next, \(\langle\sigma_z\rangle^+=\varphi[I_z]\): for \(M<N\), \(\varphi^1_{B_N}[z\lra\partial B_N]\le\varphi^1_{B_N}[z\lra\partial B_M]\to\varphi[z\lra\partial B_M]\) as \(N\to\infty\), which decreases to \(\varphi[I_z]\) as \(M\to\infty\); and \(\varphi^1_{B_N}[z\lra\partial B_N]\ge\varphi[I_z]\) as in (i). Since \(I_z\subset A_z\),
\[
\langle\sigma_0;\sigma_x\rangle^+\le\Cov_\varphi(\ind_{A_0},\ind_{A_x})+\varphi[A_0\setminus I_0]+\varphi[A_x\setminus I_x].
\]
The event \(A_0\) is measurable with respect to \(D_{B_n}\), and \(A_x\) with respect to the coordinates outside \(D_{B_{2n-1}}\) because \(\|x\|_\infty\ge4n\). As in (iii), \(|\Cov_\varphi(\ind_{A_0},\ind_{A_x})|\le Cn^de^{-cn}\). By translation invariance and Proposition~\ref{prop:geom}(b), which applies because \(\beta>\bc(\Delta)\) by (i), \(\varphi[A_x\setminus I_x]=\varphi[A_0\setminus I_0]\le Ce^{-cn}\). Hence \(\langle\sigma_0;\sigma_x\rangle^+\le Ce^{-c\|x\|_\infty}\) for \(\|x\|_\infty\ge4\), and for the finitely many other \(x\) we enlarge \(C\). This proves Theorem~\ref{thm:main}. \qed

\begin{remark}
On \(\Rl\), conclusions (ii) and (iii) also follow directly from Theorem~\ref{thm:lift}(c),(d). The proof above uses Theorem~\ref{thm:lift} only through Proposition~\ref{prop:criterion}(b), via its parts (a) and (b).
\end{remark}

\section{The lift layer: proof of Theorem~\ref{thm:lift}}\label{sec:lift}

Throughout this section \(d\ge3\), \(\Delta\ge-\log2\) and \(\beta>\bc(\Delta)\) are fixed, so \(J=\beta/4>0\) and \(K=(\Delta+\log2)/2\ge0\). Box radii are measured in the base lattice, and the diameter of a set of vertices of \(\G\) is the \(\ell^\infty\) diameter of its projection to \(\Z^d\).

\subsection{Lifted FK, Edwards--Sokal and uniqueness}

The Ising model on \(\G\) is ferromagnetic, so it has an FK representation with cluster weight \(2\) and an Edwards--Sokal coupling \cite{es}, \cite[Chapter~1]{grimmett-rcm}: under the free FK measure on a finite graph, giving each cluster an independent uniform sign produces the free Ising measure, and \(\langle\tau_A\rangle=\phi[F_A]\), where \(F_A\) is the event that every cluster meets \(A\) an even number of times \cite[(2.5), p.~7]{dgr}. With wired boundary conditions, the boundary cluster receives the sign \(+\) and the others fair signs. The wired FK measure on \(\hB_N\) corresponds to the Ising model with the spins of \(\hB_N\) that have a neighbour outside pinned to \(+\), that is, to the plus boundary condition on \(\hB_{N-1}\).

\begin{lemma}\label{lem:liftunique}
(a) The free and wired infinite-volume lifted FK measures coincide at every \(\beta\ge0\).
(b) The free and wired infinite-volume DRCM measures coincide: \(\varphi^0=\varphi^1\).
\end{lemma}

\begin{proof}
(a) The graph \(\G\), with the vertical edges omitted when \(K=0\), is connected, of bounded degree, amenable, and transitive under the group generated by the translations of \(\Z^d\) and the exchange of the two sheets, which preserves the couplings. The couplings \(J,K\) satisfy conditions (C1)--(C4) of Raoufi \cite[p.~3]{raoufi}, and \cite[Corollary~3, p.~5]{raoufi} gives uniqueness of the infinite-volume FK-Ising measure.
(b) By \cite[Theorem~1, p.~3]{raoufi}, the free Ising state on \(\G\), which is invariant under the same group, is \(\frac12(\langle\cdot\rangle^++\langle\cdot\rangle^-)\). By Lemma~4.1 of \cite{gkp} and passage to the limit, the free and plus Blume--Capel states are the images of the free and plus Ising states, so \(\langle\cdot\rangle^0_{\beta,\Delta}=\frac12(\langle\cdot\rangle^+_{\beta,\Delta}+\langle\cdot\rangle^-_{\beta,\Delta})\). Given a Blume--Capel configuration, let \(\psi_x=\sigma_x^2\) and open each edge with \(\sigma_x=\sigma_y\neq0\) independently with probability \(p\). This kernel is local and invariant under \(\sigma\mapsto-\sigma\). Applied to the plus (respectively free) finite-volume measures on \(B_n\) it produces \(\varphi^1_{B_n}\) (respectively \(\varphi^0_{B_n}\)) by the Edwards--Sokal coupling of Section~\ref{sec:setting}, so applied to the infinite-volume states it produces \(\varphi^1\) and \(\varphi^0\). By flip invariance of the kernel, \(\varphi^0=\frac12(\varphi^1+\varphi^1)=\varphi^1\).
\end{proof}

\subsection{The absorbing crossing cluster: proof of Theorem~\ref{thm:lift}(a)}\label{sec:slab}

We follow Pisztora's renormalization \cite[Section~3]{pisztora} on full-fibre slices. The input that replaces slab percolation is \cite[Theorem~1.5]{gkpps}; the passage from local uniqueness to slab order follows the template of Severo \cite[Proposition~2.4]{severo} and the paragraph after Remark~1.6 of \cite{gkpps}.

\emph{Step A: slab order for the Blume--Capel model.} Fix \(L\) large, put \(W=10L\) and \(S_N=[-W,W]^{d-2}\times[-N,N]^2\). Index blocks by the points \(z\) of a two-dimensional square grid such that the physical centres \(Lz\) have vanishing first \(d-2\) coordinates and last two coordinates at distance at least \(10L\) from the boundary of \(S_N\), so that \(B_{10L}(Lz)\subset S_N\). Under the free DRCM on \(S_N\), let \(\eta_z\) be the indicator of \(U(L)\) centred at \(Lz\). By the domain Markov property and the uniformity of Theorem~\ref{thm:LU} over boundary conditions, \(\PP(\eta_z=1\mid\eta_y,\ \|y-z\|_\infty\ge21)\ge1-\varepsilon_L\) with \(\varepsilon_L\to0\), uniformly in \(N\) and \(z\). By Liggett, Schonmann and Stacey \cite{lss}, used exactly as in \cite[p.~5]{gkpps}, \(\eta\) dominates Bernoulli site percolation with parameter \(p_L\to1\); fix \(L\) with \(p_L\ge0.99\). For Bernoulli site percolation with parameter at least \(0.99\) on any square \([-m,m]^2\cap\Z^2\), any two sites are joined inside the square with probability at least \(\frac14\). Indeed, if they are not joined then one of them is closed, or a simple closed \(*\)-circuit or a \(*\)-path between two sides of the square separates them; a separator with \(k\) sites passes within distance \(2k\) of one of the two sites, so there are at most \(50k^2 8^{k-1}\) of them, and with \(q=1-p\le0.01\) the failure probability is at most \(2q+50q(1+8q)/(1-8q)^3<\frac34\). By the definition of \(U(L)\), a path of \(\eta\)-open blocks induces an open path joining the corresponding physical blocks \cite[p.~5]{gkpps}. Hence, for any two blocks \(z,z'\), the increasing event that \(B_{8L}(Lz)\) and \(B_{8L}(Lz')\) are joined by an open path in \(S_N\) has probability at least \(\frac14\). Every \(x\in S_N\) lies in a box \(Q_x\), of radius at most \(C_dL\) and intersected with \(S_N\), that contains \(x\) and \(B_{8L}(Lz)\) for some block \(z\). Under the free measure each site is occupied with conditional probability at least \(a_*=e^{\Delta-2d\beta}/(1+2e^{\Delta+2d\beta})\) and each edge between occupied sites is open with conditional probability at least \(\tanh\beta\), so the increasing event that all sites and edges of \(Q_x\) are occupied and open has probability at least \(b_L>0\), uniformly in \(N\) and \(x\). On the intersection of this event for \(x\), the same event for \(y\), and the connection event of the two corresponding blocks, \(x\) and \(y\) are connected. By the FKG inequality and the Edwards--Sokal identity \cite[(1.8), p.~4]{gkpps}, with \(\delta_{\mathrm{BC}}=b_L^2/4\),
\begin{equation}\label{eq:slabBC}
\inf_{N\ge1}\inf_{x\neq y\in S_N}\langle\sigma_x\sigma_y\rangle^0_{S_N,\beta,\Delta}\ge\delta_{\mathrm{BC}}>0,
\end{equation}
where for \(N\le C_dL\) we fill the whole slab instead.

\emph{Step B: slab order on the lift.} By \cite[Corollary~4.3]{gkp}, for distinct base sites \(x,y\) and any sheets, \(\langle\tau_{x,i}\tau_{y,j}\rangle^{\mathrm{free}}_{\hat S_N}=\langle\sigma_x\sigma_y\rangle^0_{S_N}\ge\delta_{\mathrm{BC}}\), and by the Edwards--Sokal coupling this is the free lifted FK probability that \((x,i)\) and \((y,j)\) are connected. For the two sites over the same base site, choose a neighbouring base site \(z\in S_N\); by the FKG inequality, \(\phi^f[(x,0)\lra(x,1)]\ge\phi^f[(x,0)\lra(z,0)]\,\phi^f[(z,0)\lra(x,1)]\ge\delta_{\mathrm{BC}}^2\). This handles \(K=0\) without using an absent edge. To pass to slabs with one thin direction, as used by Pisztora, join two vertices by at most \(d-1\) overlapping translated two-dimensional slabs changing one long coordinate at a time; by domain monotonicity and the FKG inequality the free point-to-point connection probability in every slab \([-W,W]\times[-N,N]^{d-1}\) is at least \(\delta:=\min(\delta_{\mathrm{BC}},\delta_{\mathrm{BC}}^2)^{d-1}\). Pisztora's chaining \cite[Lemma~3.3]{pisztora} gives the same bound in rectangles of bounded aspect ratio.

\emph{Step C: exploration.} Every conditioning on the configuration outside a full-fibre slice induces a boundary partition, and the probability of an increasing connection event is at least its free value. Every \(J\)-edge opens with conditional probability at least \(r_J=p_J/(p_J+2(1-p_J))=\tanh J\), and advancing \(J\)-edges between neighbouring base slices are available in both sheets, including when \(K=0\). With slices of width \(W\) in a box of radius \(n\):
\begin{enumerate}
\item each of the \(\lfloor n/W\rfloor\) disjoint slices contains a crossing between two prescribed points of its long faces with conditional probability at least \(\delta\), so a coordinate crossing is absent with probability at most \((1-\delta)^{\lfloor n/W\rfloor}\);
\item exploring a crossing slice by slice, the current exit vertex has a fixed same-sheet neighbour in the fresh slice, which is joined to a cluster crossing all long directions of the slice with probability at least \(r_J\delta^{2(d-1)}\); Pisztora's induction \cite[Lemma~3.4, (3.23)--(3.24), pp.~445--447]{pisztora} gives a cluster crossing in all coordinate directions except with probability \(Cn^{d-1}(1-r_J\delta^{2(d-1)})^{\lfloor n/W\rfloor}\);
\item for a crossing cluster and a disjoint open path of projected diameter at least \(g\), reveal slices in a coordinate direction in which the path spans at least \(g\); at each fresh slice reached by both, choose one exit vertex of each in a fixed order, open their advancing edges (conditional cost at least \(r_J^2\)) and join the two new vertices inside the slice (conditional probability at least \(\delta\)). The induction of \cite[(3.19), pp.~446--447]{pisztora} gives failure probability at most \(C_dn^{2d-1}(1-r_J^2\delta)^{\lfloor g/W\rfloor-1}\); the two sheets multiply the number of endpoint pairs by at most four.
\end{enumerate}
With \(g=ak\) and \(n=k\), the polynomial prefactors are absorbed. Two distinct crossing clusters are excluded by the same merging bound. All estimates hold under every boundary partition, so conditioning from \(\hB_{2k}\) to \(\hB_k\) preserves them. This proves Theorem~\ref{thm:lift}(a). The estimates use projected diameters of open paths, not their numbers of edges.

\subsection{A superpolynomial bound on the boundary influence}\label{sec:superpoly}

\begin{proposition}\label{prop:superpoly}
There are \(\gamma>1\) and \(c,C>0\) such that \(\dl(L)\le C\exp[-c(\log L)^\gamma]\) for every \(L\ge2\).
\end{proposition}

The proof follows Sections~4--5 of \cite{dgr} on the multigraph \(\G\), with the inputs and modifications described in this subsection. We use the random-current representation and the switching lemma on finite subgraphs of \(\G\) with a ghost vertex, as in \cite[Section~2.2]{dgr}; all couplings are non-negative, so Griffiths' inequalities \cite[(2.7)--(2.8), p.~7]{dgr} hold. There are finitely many edge types, each with a strictly positive coupling.

\emph{Box connectivity.} Fix \(1<\alpha<\alpha'<d-1\), which is possible because \(d\ge3\). Theorem~\ref{thm:lift}(a) replaces \cite[(3.1), p.~10]{dgr}. The proof of \cite[Lemma~3.1, p.~10]{dgr}, which uses \cite{lss} and Deuschel--Pisztora \cite{dp}, then gives on full-fibre boxes, for \(n\le N\le\exp(n^{\alpha'})\) and \(B_n(x),B_n(y)\subset B_N\),
\begin{equation}\label{eq:boxconn}
\phi^f_{\hB_N}\big[\hB_n(x)\lra\hB_n(y)\big]\ge1-\exp(-cn^{d-1}).
\end{equation}
We use coarse axial adjacency, keep the threshold for the high-density cluster at three quarters when moving the observation box by one coarse step, and include in every good-block test the crossing of a fixed smaller core, so that adjacent good blocks are glued deterministically by absorption. The exponent \(\alpha'\) allows \eqref{eq:boxconn} at any fixed fraction of \(n\) when \(N=\exp(n^\alpha)\).

\emph{Connection of boxes by double currents.} The analogue of \cite[Proposition~4.1, p.~13]{dgr} holds on \(\G\): for \(N\ge2n\) and sources \(w,z\) outside \(\hB_n(x)\cup\hB_n(y)\subset\hB_N\), the two boxes are connected by \(\mathbf n_1+\mathbf n_2\) with probability at least \(1-e^{-cn^{d-1}}\). The proof is that of \cite{dgr}: \cite[(4.1)]{dgr} is the switching lemma and Griffiths' inequalities on the multigraph with the two inner boxes contracted; \cite[(4.2)]{dgr} follows from the Edwards--Sokal identity, the FKG inequality and \eqref{eq:boxconn}; and \cite[(4.3)]{dgr} follows from four applications of the parity comparison below. The event that the two boxes are not connected is measurable with respect to the currents outside them, by taking the last exit from the first box before the first entrance into the second.

\begin{lemma}[parity comparison; {\cite[Lemma~4.2, (4.4), p.~14]{dgr}} on \(\G\)]\label{lem:parity}
For every \(\varepsilon>0\) and \(n\) large, every even \(A\subset\hB_n\) of vertices with a neighbour outside \(\hB_n\) satisfies \(\phi^f_{\hB^\bullet_n}[F_A]\le e^{\varepsilon n^{d-1}}\phi^f_{\hB_n}[F_A]\), where \(\hB^\bullet_n\) is \(\hB_n\) with all edges of \(\hB_{n/2}\) open.
\end{lemma}

\begin{proof}
Write \(\omega\le\omega^\bullet\) for a coupling of \(\phi^f_{\hB_n}\) and \(\phi^f_{\hB^\bullet_n}\) built from the inside out: we reveal deterministic rings of edges in order of increasing radius and, given the joint history, couple the two conditional laws of the next ring monotonically. By backward induction on the number of remaining rings, the conditional law of the unrevealed part of each configuration given the joint history is its own FK law with the induced boundary partition, also on events defined by stopping rules that are measurable with respect to the joint history.

Fix a large integer \(k\) and radii \(\rho\in[5n/8,7n/8]\) that are multiples of \(24k\). For each base site \(u\in k\Z^d\) with \(\|u\|_\infty=\rho\), let \(D_u=B_\rho\cap B_{8k}(u)\) and \(D'_u=B_\rho\cap B_{3k}(u)\). The patch \(u\) is \emph{good} if (a) \(\omega=\omega^\bullet\) on \(\hat D_u\), (b) every open path in \(\hat D_u\) of diameter at least \(k\) belongs to the unique crossing cluster of \(\hat D_u\), and (c) \(\omega\) has a crossing cluster of \(\hat D'_u\) touching all its faces. Part (c) provides an \emph{anchor} on \(\partial\hB_\rho\), since one face of \(D'_u\) lies on \(\partial B_\rho\). For neighbouring good patches, the anchored crossing of one is a path of diameter at least \(3k\) inside the larger rectangle of the other, so the anchors are connected in both configurations. For each bad \(u\), let \(F_u\) be the set of edges outside \(\hB_\rho\) meeting the one-layer outer collar of \(\hB_\rho\) inside \(\hB_{8k}(u)\), with both endpoints in \(\hB_{\rho+1}\), and \(F=\bigcup_{u\text{ bad}}F_u\). Opening \(F\) connects all boundary vertices of \(\hB_\rho\) within \(B_{5k}(u)\): on a face one steps out, moves tangentially and steps back, and two adjacent faces are joined along the outer ridge where two coordinates equal \(\rho+1\) in absolute value; full fibres and all four inter-fibre edges allow any sheet without using a vertical edge. This costs at most \(Ck^{d-1}\) edges per bad patch. After opening \(F\), all good anchors and all boundary vertices above bad patches lie in one component in \(\omega\).

We claim that after opening \(F\) in both configurations, the boundary partitions induced on the unrevealed edges coincide. Monotonicity gives one inclusion. Conversely, take an \(\omega^\bullet\)-open path inside the revealed region between two boundary vertices. If it uses no edge where \(\omega\neq\omega^\bullet\), it is \(\omega\)-open. Otherwise, consider its endpoint \(v\): if \(v\) lies above a bad patch it is in the common component; if \(v\) is within distance \(k\) of a good centre \(u\), the path leaves \(\hat D_u\) before its first discrepancy, so its initial segment is \(\omega\)-open of diameter at least \(k\), belongs to the crossing cluster of \(\hat D_u\) by (b), and hence to the anchor of \(u\). The same holds at the other endpoint, and both endpoints are in the common component.

The number of bad patches is controlled by two counts. Geometric failures of (b) or (c) have probability at most \(Ce^{-ck}\) under every boundary partition; partitioning the patches into \(O_d(1)\) classes with disjoint neighbourhoods and conditioning sequentially, a fixed positive fraction of failures has probability at most \(\exp(-c_kn^d)\). For the discrepancies, tile the deterministic annular envelope by boxes of a large fixed size \(M\) and condition successively outside them; the sums of open edges are stochastically bounded by independent sums in free and wired boxes, up to an interface error \(O(n^d/M+Mn^{d-1})\). By Lemma~\ref{lem:liftunique}(a) and \cite[Corollary~3]{raoufi}, these sums have the same limiting density for each edge type, so by large deviations for bounded independent variables the number of edges where \(\omega\neq\omega^\bullet\) in the envelope is at most \(\eta n^d\) with probability at least \(1-\exp(-c_\eta n^d)\). Since patches overlap boundedly, choosing \(k\) large and \(\eta\) small compared with \(k^{-d}\), outside an event of probability \(\exp(-cn^d)\) some radius \(\rho\) among the \(\asymp n/k\) candidates, each carrying \(O((n/k)^{d-1})\) patches, has \(|F|\le\varepsilon n^{d-1}\).

Stop at the first such radius; the stopping rule and \(F\) are measurable with respect to the revealed edges. Given the joint history, the event \(F_A\) is increasing, so by the FKG inequality its conditional \(\omega^\bullet\)-probability is at most its conditional \(\omega^\bullet\)-probability given that \(F\) is open. Because the induced partitions agree, this equals the conditional \(\omega\)-probability given that \(F\) is open, which is at most \(r_*^{-|F|}\) times the conditional \(\omega\)-probability of \(F_A\), where \(r_*>0\) is the minimal single-edge insertion probability. Averaging over histories and adding \(\exp(-cn^d)\) for the failure to stop, and using \(\phi^f_{\hB_n}[F_A]\ge\exp(-Cn^{d-1})\) for even \(A\) (wire the connected outer surface of \(\hB_n\)), we obtain the claim after adjusting \(\varepsilon\).
\end{proof}

\emph{Current surgery.} The combinatorial input of \cite[Lemma~5.2, p.~18]{dgr} is replaced by the following lemma, which is simpler on \(\G\) because every vertex has a twin in its fibre with the same inter-fibre neighbours.

\begin{lemma}[twin lanes]\label{lem:twin}
Let \(\Lambda\) be a finite full-fibre box and \(B\subset\Lambda\) a full-fibre box whose base contains an edge. Let \(A_1,A_2\subset\Lambda\) be disjoint sets of vertices that both meet \(B\). There is a path \(\Pi=(v_0,\dots,v_k)\) in \(B\) with \(v_0\in A_1\), \(v_k\in A_2\), interior vertices outside \(A_1\cup A_2\), which is a geodesic of \(\G\) of minimal length among the paths in \(B\) from \(A_1\cap B\) to \(A_2\cap B\), and such that the set
\[
T=\{v\in\Lambda\setminus A_1:\ \mathrm{dist}_\G(v,\Pi\setminus\{v_0\})=1\}
\]
together with \(v_k\) induces a connected subgraph of \(\G\). All vertices of \(T\cup\{v_k\}\) lie within graph distance \(1\) of \(\Pi\), and none except \(v_k\) lies on \(\Pi\).
\end{lemma}

\begin{proof}
If the endpoints of a shortest path have distinct base sites, their \(\G\)-distance is the \(\ell^1\) distance of the base sites and is attained in \(B\) by any monotone base path with arbitrary sheets; we use such a path. If they are the two vertices of one fibre, their distance is \(1\) if vertical edges are present and \(2\) otherwise, through a neighbouring base site in \(B\). Hence for \(k\ge2\) every edge of \(\Pi\) is inter-fibre and the interior base sites are distinct from each other and from the other base sites of \(\Pi\). Interior vertices avoid \(A_1\cup A_2\) by minimality. If \(k=1\), every vertex of \(T\) is adjacent to \(v_1=v_k\). Let \(k\ge2\) and, for \(0<i<k\), let \(h_i\) be the other vertex in the fibre of \(v_i\); then \(h_i\in B\setminus\Pi\). If \(h_i\in A_1\), then \(h_i,v_{i+1},\dots,v_k\) would be a shorter path in \(B\), and if \(h_i\in A_2\), then \(v_0,\dots,v_{i-1},h_i\) would be; so \(h_i\notin A_1\cup A_2\), and \(h_i\in T\) because it is adjacent to \(v_{i+1}\). The vertices \(h_1,\dots,h_{k-1},v_k\) form a path, since inter-fibre adjacency is complete bipartite. Every \(v\in T\) is adjacent to some \(v_i\), \(1\le i\le k\): if \(i=k\) it is adjacent to \(v_k\); if the edge \(vv_i\) is vertical then \(v=h_i\); otherwise \(v\) is adjacent to \(h_i\). So \(T\cup\{v_k\}\) is connected.
\end{proof}

With Lemma~\ref{lem:twin} applied to \(A_1=C_{\mathbf n_1+\mathbf n_2}(S)\) and \(A_2=C_{\mathbf n_1}(y)\), the surgery of \cite[Lemma~5.4, p.~19]{dgr} holds with \(E_1(\Pi)\) in place of \(E_2(\Pi)\) and without the requirement that \(A_2\cap B\) contain a vertex with two neighbours in \(A_2\). The three steps are: erase \(\mathbf n_1\) on the edges at the interior vertices of \(\Pi\) and \(\mathbf n_2\) on the edges leaving them; set \(\mathbf n_2=2\) on \(\Pi\) and on the edges at \(v_k\); and pair the new sources inside the connected graph \(T\cup\{v_k\}\), toggling each current along the mod-\(2\) sum of the pairing paths (subtracting where the current is at least \(2\), adding otherwise). For \(\mathbf n_1\), pair the symmetric difference of the intermediate source set with \(\{x,y\}\). This restores the sources, keeps positive edges positive, changes only edges of \(E_1(\Pi)\) with new values at most the old ones or at most \(2\), and creates no connection into the protected cluster except at the endpoints \(v_k\); this is property (d) of \cite[Lemma~5.4]{dgr}, which the reconstruction step uses. For a positive coupling \(J_e\), \(\sum_{s}(J_e^{s}/s!)/(J_e^{m}/m!)\le e^{J_e}+2e^{J_e}\max(1,J_e^{-2})\) over the values \(s\) that the surgery can map to \(m\), so the reconstruction costs \(\exp(C|E|)\) for finitely many positive edge types. We choose the candidate blocks inside \(\hB_{N/2}\) for central source edges; every source-to-boundary current path still crosses order \(N/n\) of them, and the surgery tubes avoid the ghost edges.

\begin{proof}[Proof of Proposition~\ref{prop:superpoly}]
Let \(N=\exp(n^\alpha)\). With the ingredients above, the proofs of \cite[Lemmas~4.3 and~4.4, pp.~17 and 20--25]{dgr} carry over: the event \(\mathcal C\) and the events \(\mathcal B_{x,y}\) are defined with blocks meeting \(C_{\mathbf n_1}(y)\) instead of blocks containing a vertex with two neighbours in it, and the multivalued-map principle \cite[Lemma~5.1, p.~17]{dgr} bounds their probabilities by \(e^{-cn^{d-1}}\), since block counts are polynomial in \(N\), each surgery changes \(O(n)\) edges, and strongly disjoint blocks have disjoint surgery supports. By \cite[(4.8), p.~16]{dgr}, for a central edge \(e=xy\) the gap between the wired FK measure with ghost and the free one is at most \(\frac{p_e}2\langle\sigma_x\sigma_y\rangle^+P^{\{x,y\},\emptyset}[x\nlra y]\le e^{-cn^{d-1}}=\exp[-c(\log N)^{(d-1)/\alpha}]\). The fully wired FK occupation on \(\hB_N\) equals the plus-boundary Ising occupation on \(\hB_{N-1}\), which is the ghost measure there, and the free FK measure on \(\hB_N\) dominates the free FK measure on \(\hB_{N-1}\); so the same bound holds for \(\phi^w_{\hB_N}[\omega_e]-\phi^f_{\hB_N}[\omega_e]\) after a unit shift of the radius. By domain monotonicity and because dyadic changes of \(n\) change \(\log N\) by a bounded factor, the bound extends to all \(L\), with \(\gamma=(d-1)/\alpha>1\), uniformly over the edge types.
\end{proof}

\subsection{From a superpolynomial to an exponential rate}\label{sec:bootstrap}

\emph{Dynamics.} On a finite full-fibre box \(\hB\) with a boundary partition, the single-edge heat-bath dynamics attaches to every edge an independent rate-one Poisson clock and uses independent uniform marks; at a ring of \(e\) with mark \(U\), it sets \(\omega_e=\ind\{U<p_e(\omega)\}\), where \(p_e(\omega)=p_e\) if the endpoints of \(e\) are connected in \(\omega\setminus e\) (with the boundary identifications) and \(p_e/(2-p_e)\) otherwise. The rule is increasing in \(\omega\), so all chains driven by the same clocks and marks are ordered if their initial states and boundary partitions are. The \emph{local extremal chains} on \(\hB\) are the free chain started from all-closed and the wired chain started from all-open. Free and wired connections sandwich the connections induced by any configuration outside \(\hB\), so every chain on a larger box with any boundary partition, run with the same clocks and marks, is sandwiched on the edges of \(\hB\) between the two local extremal chains of \(\hB\) started at the same time. For \(t\ge0\) and \(\rho\ge1\), let \(D(t,\rho)\) be the maximal probability, over the edges \(e\) anchored at the centre, that the local extremal chains on \(\hB_\rho\) disagree at \(e\) at time \(t\), and \(D(n)=D(n,n)\). Since the chains are ordered, the disagreement probability is the difference of the means; the upper law decreases and the lower law increases in time, and by domain monotonicity \(D\) is non-increasing in both arguments. For fixed \(\rho\), finite irreducible chains converge to their stationary laws, so \(\lim_tD(t,\rho)\le\dl(\rho)\), and hence \(D(n)\to0\) by Proposition~\ref{prop:superpoly}.

\begin{lemma}[coupling recurrence, after {\cite[Section~5, Theorem~16 and (11)--(13), pp.~22--23]{hs}}]\label{lem:HS}
There is \(C\) such that \(D(2n)\le C(1+s)^dD(n)^2+3\dl(s)\) for \(1\le s\le n\).
\end{lemma}

\begin{proof}
Let \(X^1\ge X^0\) be the local extremal chains on \(\hB_{2n}\), and couple \(X^1\) with a chain \(Y^1\) started from an independent sample of \(\phi^w_{\hB_{2n}}\) and driven by the same clocks and marks; then \(Y^1\le X^1\) and \(Y^1_t\) has law \(\phi^w_{\hB_{2n}}\) for every \(t\). Every edge of \(\hB_s\) is central in a box \(\hB_n(v)\subset\hB_{2n}\), and both \(X^1\) and \(Y^1\) are sandwiched by its local extremal chains, so \(X^1_n\neq Y^1_n\) somewhere on the edges of \(\hB_s\) with probability at most \(C(1+s)^dD(n)\). On this event, the marks of the independent interval \([n,2n]\) give a disagreement at the central edge \(e\) at time \(2n\) with probability at most \(D(n,2n)\le D(n)\), since both chains are sandwiched by the extremal chains started at time \(n\). On the complementary event, both chains are sandwiched on \([n,2n]\) between the free and wired chains on \(\hB_s\) started at time \(n\) from the common restriction of \(Y^1_n\); dropping the event, the expected difference of these two chains at \(e\) at time \(2n\) is at most \(\phi^w_{\hB_s}[\omega_e]-\phi^f_{\hB_s}[\omega_e]\le\dl(s)\), because the restriction of \(Y^1_n\) lies stochastically between \(\phi^f_{\hB_s}\) and \(\phi^w_{\hB_s}\), which are stationary for these chains. Hence \(\E X^1_{2n}(e)-\E Y^1_{2n}(e)\le C(1+s)^dD(n)^2+\dl(s)\). The same holds for \(X^0\) and a free stationary comparator \(Y^0\), and \(\E Y^1(e)-\E Y^0(e)\le\dl(2n)\le\dl(s)\). Adding the three differences gives the claim.
\end{proof}

From Lemma~\ref{lem:HS} and Proposition~\ref{prop:superpoly} we get \(D(n)=O_M(n^{-M})\) for every \(M\). Indeed, let \(a_j=-\log D(2^j)\to\infty\) and fix \(M\). While \(a_j<Mj\log2\), take \(s=\lceil\exp((3a_j/c)^{1/\gamma})\rceil\); then \(\log s=O(j^{1/\gamma})=o(j)\), \(d\log(1+s)=o(a_j)\) and \(\dl(s)\le Ce^{-3a_j}\), so \(a_{j+1}\ge\frac32a_j\) eventually, which forces \(a_j\) to cross the linear threshold. Above the threshold take \(s=\lfloor2^{j\vartheta}\rfloor\) with \(\vartheta=\min(\frac12,M/(2d))\); the quadratic term is \(O(2^{-3Mj/2})\) and \(\dl(s)\) is smaller than every inverse power, so \(D(2^{j+1})\le2^{-(j+1)M}\) for all large \(j\). Monotonicity in \(n\) fills the gaps.

\emph{Tiles.} Fix \(L\). Partition \(\Z^d\) into cubes of side \(L\) centred on \(L\Z^d\) and time into intervals \([b,b+L)\), \(b\in L\Z\); edges belong to the cube of their anchor. The tile \((u,b)\) is \emph{good} if the local extremal chains on \(\hB_{40L}(u)\), started at time \(b-L\) and run to time \(b+L\) with the clocks and marks of this box only, agree on the edges of \(\hB_{10L}(u)\) throughout \([b,b+L)\), and if throughout this interval their common configuration has a single cluster \(K_u\) in \(\hB_{10L}(u)\) containing every open path in \(\hB_{10L}(u)\) of diameter at least \(L\), and a crossing cluster of \(\hB_{2L}(u)\) of diameter at least \(L\). Every chain on a larger box with any boundary and initial state agrees with this common configuration on a good tile. For two good tiles at coarse \(\ell^\infty\) distance one at a common time, the small crossing of either lies in both large boxes, so their large clusters share vertices, including at corner contacts.

The probability that a tile is bad tends to zero faster than every power of \(L\). At time \(b\) the chains disagree somewhere on \(\hB_{10L}(u)\) with probability at most \(CL^dD(cL)\), since each edge is central in a box of radius \(cL\) inside \(\hB_{40L}(u)\) and the chains have age \(L\). Later disagreements require a ring at an edge of \(\hB_{10L}(u)\). For one edge \(e\) of either extremal chain, let \(m(t)=\E X_t(e)\) and \(p_e(\cdot)\) its rule; since only the clock of \(e\) changes this coordinate, \(m'(t)=\E p_e(X_t)-m(t)\), and a forced ring with a fresh mark at a deterministic time \(t\) produces mean \(m(t)+m'(t)\). The upper mean decreases and the lower mean increases, so the forced ring cannot increase their difference, which is the disagreement probability under the common mark. By the Mecke formula \cite[Chapter~4]{lp}, the expected number of rings in \(\hB_{10L}(u)\times[b,b+L)\) followed by a disagreement is at most \(CL^{d+1}D(cL)\). For the geometry, a third chain on \(\hB_{40L}(u)\), started from the free stationary law and sandwiched between the two extremal chains, has law \(\phi^f_{\hB_{40L}(u)}\) at every deterministic time and just after a forced ring. Conditioning on the exterior of the tested boxes and using Theorem~\ref{thm:lift}(a) at the initial time and after each relevant ring costs \(CL^{d+1}e^{-cL}\). The label of a tile depends only on the Poisson data in its cylinder, so labels of tiles with disjoint cylinders are independent. For the coarse adjacency \(\{|\Delta\text{time}|\le1,\ \|\Delta\text{space}\|_\infty\le100\}\) of degree \(D_d\), every self-avoiding path of \(m\) tiles contains at least \(m/k_d\) tiles with disjoint cylinders, so all its tiles are bad with probability at most \(p_L^{m/k_d}\), and at one large fixed \(L\) the bound \(D_d^mp_L^{m/k_d}\) is summable. Hence the bad component of a tile has exponential tails in spatial radius and temporal depth. Lemmas~4.3--4.7 of Ott \cite[Section~4, pp.~9--10]{ott} motivate this construction; we use the superpolynomial bound on \(D\) for a polynomial number of updates instead of an exponential relaxation input.

\emph{Determination.} This is the full-fibre form of the deterministic assertion of \cite[Lemma~4.4, p.~9]{ott}. Let \(\mathcal A\) be the bad component of a target tile, explored in the past half-space with the target at the right endpoint of its time slab, together with a fixed spatial and temporal enlargement that contains the tested cylinders of all neighbouring tiles. Compare two heat-bath trajectories driven by the same marks in this enlargement, with arbitrary boundary and initial conditions further out. At a time slice containing a bad tile \(v\in\mathcal A\), let \(W\) be the nearest-neighbour component containing \(v\) of the \(30\)-neighbourhood (in coarse \(\ell^\infty\) distance) of the tiles of \(\mathcal A\) at that time. Every tile of \(W\) that is bad belongs to \(\mathcal A\), and every face-neighbour of \(W\) outside \(W\) is good: it is within \(31\) coarse units of a tile of \(\mathcal A\), and a bad one would belong to \(\mathcal A\) and hence to the neighbourhood, contradicting maximality of \(W\). For a component \(H\) of the complement of \(W\), the set \(S_H\) of tiles of \(H\) with a face-neighbour in \(W\) is \(*\)-connected by Tim\'ar's lemma \cite[Lemma~2, p.~4]{timar} applied to \(\Z^d\) and the \(*\)-graph (for a bounded \(H\), take the visible boundary of \(W\) from a point of \(H\)). Hence the clusters \(K_q\), \(q\in S_H\), are all connected in the union of their patches. These patches avoid the edges anchored in \(v\), since \(v\) is at distance at least \(30\) from the complement of \(W\).

Consider an update at an edge \(e\) anchored in a tile of \(W\) and assume both trajectories agree on \(W\) just before it. To decide whether the endpoints of \(e\) are connected off \(e\), decompose a path in one trajectory into its excursions outside \(W\). An excursion lies in one component \(H\), and its exit and re-entry ports lie in tiles of \(S_H\). If the excursion stays in the union of the patches \(\hB_{10L}(q)\), its edges agree in both trajectories. Otherwise it leaves the patch of its first port; since the port lies within \(L/2+1\) of the centre of its tile and the patch has radius \(10L\), its initial segment up to that exit is an open path in the patch of diameter at least \(L\), hence lies in \(K_q\); the same holds for its final segment. The chain of clusters \(K_q\) along \(S_H\) shortcuts the excursion by known edges avoiding \(e\). So both trajectories make the same decision. A wired outer boundary of a simulation box is treated in the same way: a path through the wired vertex splits into two arms, both of which lie in the unbounded complementary component of \(W\) once the enlargement of \(\mathcal A\) is inside the box, while bounded holes lie inside the coordinate span of \(W\). By induction over the finitely many rings in \(\mathcal A\), in chronological order, starting from good predecessors (no ring occurs at a deterministic tile boundary almost surely), the two trajectories agree at the target.

\emph{Conclusion.} Run the two extremal chains on \(\hB_R\) from time \(-T\) with the same marks. At time \(0\) they agree at a central edge unless the enlarged bad component of the target tile does not fit in \(\hB_R\times[-T,0]\), which has probability at most \(C(e^{-cR/L}+e^{-cT/L})\) at the fixed \(L\). Letting \(T\to\infty\), the disagreement probability tends to the difference of the stationary means, so we obtain the following.

\begin{proposition}\label{prop:liftexp}
\(\dl(R)\le Ce^{-cR}\) for every \(R\ge1\). Consequently, for every finite edge set \(U\) in a box \(\hB_R\) and every boundary partition, the total variation distance between the restriction to \(U\) of the lifted FK measure on \(\hB_R\) and that of the infinite-volume lifted FK measure is at most \(C|U|e^{-c\,\mathrm{dist}(U,\partial\hB_R)}\).
\end{proposition}

The second statement follows by sandwiching all boundary conditions between free and wired with a monotone coupling and summing the single-edge gaps. This proves Theorem~\ref{thm:lift}(b).

\subsection{Spins and the joint law: proof of Theorem~\ref{thm:lift}(c),(d)}\label{sec:liftspins}

Let \(\phi\) be the infinite-volume lifted FK measure. By Theorem~\ref{thm:lift}(a) at the radii \(2^jr\), with the absorbed diameter a fixed small fraction of each radius, an open arm from a vertex to distance \(r\) joins the crossing cluster at the first scale, and the crossing cluster of each scale has diameter large enough to be absorbed at the next one. Summing the failure probabilities,
\begin{equation}\label{eq:liftarm}
\phi[z\lra\partial\hB_r(z),\ z\nlra\infty]\le Ce^{-cr}.
\end{equation}
The same local uniqueness excludes two infinite clusters. In the plus Edwards--Sokal coupling on \(\G\), finite clusters receive independent fair signs and the infinite cluster receives \(+\) \cite[(2.6), p.~7]{dgr}. With \(I_z=\ind\{z\lra\infty\}\) this gives, for vertices \(z\neq z'\) of \(\G\),
\[
\Cov^+(\tau_z,\tau_{z'})=\phi[z\lra z',\ z\nlra\infty]+\Cov_\phi(I_z,I_{z'}).
\]
At base separation \(r\), replace each \(I\) by the arm to distance \(\lfloor r/4\rfloor\) at a cost \(Ce^{-cr}\) by \eqref{eq:liftarm}, and bound the covariance of the two arm events with Proposition~\ref{prop:liftexp} in a box of radius \(r/2\) around the first vertex, the other arm event being measurable outside it; this is the scheme of \cite[(1.8)--(1.10), p.~4]{dgr}. The first term is at most \(Ce^{-cr}\) by \eqref{eq:liftarm}. Hence \(0\le\Cov^+(\tau_z,\tau_{z'})\le Ce^{-c\|x-x'\|_\infty}\) for base sites \(x\neq x'\) of \(z,z'\). Since \(\sigma_x=\frac12(\tau_{x,0}+\tau_{x,1})\) under the image of the plus state, Theorem~\ref{thm:lift}(c) follows.

For (d), \(\varphi^0=\varphi^1=\varphi\) by Lemma~\ref{lem:liftunique}(b), and \(\varphi\) is the image of the plus Blume--Capel state under the kernel of that proof. Let \(A\in\sigma(B_n)\) and let \(B\) be a cylinder event in \(\sigma(\Z^d\setminus B_{2n})\), \(n\ge2\). The two events use disjoint sets of bond marks, so integrating out the marks, \(\Cov_\varphi(\ind_A,\ind_B)=\Cov^+(f,g)\) for functions \(f,g\in[0,1]\) of the lifted spins over \(B_{n+1}\) and over \(\Z^d\setminus B_{2n-1}\). The lifted plus state is associated \cite{fkg}. Put \(F=\sum_i\mathrm{osc}_i(f)\tau_i/2\) and \(G=\sum_j\mathrm{osc}_j(g)\tau_j/2\), where \(\mathrm{osc}_i\) is the oscillation in the coordinate \(i\). Then \(F\pm f\) and \(G\pm g\) are increasing, and adding the four non-negative covariances in pairs gives \(|\Cov^+(f,g)|\le\Cov^+(F,G)\); this is the mechanism of Newman's covariance inequality \cite{newman}. Each oscillation is at most one, so
\[
|\Cov_\varphi(\ind_A,\ind_B)|\le\frac14\sum_{x\in B_{n+1}}\sum_{y\notin B_{2n-1}}\sum_{i,j}\Cov^+(\tau_{x,i},\tau_{y,j})\le C(n+1)^{2d-1}e^{-cn}.
\]
Approximation of exterior events by cylinder events in \(L^1(\varphi)\) and the bound \(\frac14\) for small \(n\) give Theorem~\ref{thm:main}(iii) for \(\varphi\). This proves Theorem~\ref{thm:lift}. \qed

\section{A monotone block dynamics for the DRCM}\label{sec:block}

Throughout this section \(\beta>0\) and \(\Delta\in\R\) are arbitrary. For a vertex \(x\), let \(\bb_x=\{\psi_x\}\cup\{\omega_e:e\ni x\}\) be the \emph{vertex-plus-star block}, with the \(2d\) edges at \(x\) in a fixed order \(e_1,\dots,e_{2d}\), \(e_j=xy_j\). For a configuration \(\eta\) of all coordinates other than \(\bb_x\), boundary condition included, let \(\pi_x(\cdot\mid\eta)\) be the conditional law of the block; by the domain Markov property it is \(\varphi^\eta_{\{x\}}\).

\begin{lemma}[block law]\label{lem:block}
Let \(S=S(\eta)=\{j:\psi_{y_j}=1\}\), and let \(\cP=\cP(\eta)\) be the partition of \(S\) by connectivity in \(\eta\); paths cannot use \(\bb_x\), and connections through the boundary condition count. Call \(\ell_x(\eta)=(S,\cP)\) the \emph{local datum}, and order local data by \((S,\cP)\le(S',\cP')\) if \(S\subset S'\) and the restriction of \(\cP'\) to \(S\) is coarser than or equal to \(\cP\). For \(T\subset S\), let \(c_\cP(T)\) be the number of classes of \(\cP\) met by \(T\).
\begin{enumerate}
\item[(a)] \(\pi_x(\psi_x=0\mid\eta)\propto1\) and \(\pi_x(\psi_x=1,\ \text{open star set }T\mid\eta)\propto w\,r^{|S|}q^{|T|}2^{1-c_\cP(T)}\) for \(T\subset S\). So \(\pi_x(\cdot\mid\eta)\) depends on \(\eta\) only through \(\ell_x(\eta)\), and \(\eta\le\eta'\) implies \(\ell_x(\eta)\le\ell_x(\eta')\).
\item[(b)] The sequential thresholds \(t_0(\eta)=\pi_x(\psi_x=1\mid\eta)\) and
\[
t_j(\eta,\psi_x,s_{<j})=\pi_x\big(\omega_{e_j}=1\mid\psi_x,\ \omega_{e_k}=s_k\ (k<j),\ \eta\big),
\]
in which the later star edges are integrated out, are increasing in all their arguments. Moreover, conditioning a later star edge \(e_k\), \(k>j\), to be open does not decrease \(t_j\).
\item[(c)] \(\pi_x(\cdot\mid\eta)\) is positively associated.
\item[(d)] For \(U=(U_0,\dots,U_{2d})\) i.i.d.\ uniform, the map \(F_x(\eta,U)\) that sets \(\psi_x=\ind\{U_0<t_0(\eta)\}\) and then \(\omega_{e_j}=\ind\{U_j<t_j(\eta,\psi_x,\omega_{e_{<j}})\}\) for \(j=1,\dots,2d\) has law \(\pi_x(\cdot\mid\eta)\) and is increasing in \(\eta\) for every \(U\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Apply \eqref{eq:drcm} to the region \(\{x\}\). Occupying \(x\) contributes \(w\), a factor \(r\) for each occupied neighbour, and \(q\) for each open star edge. When \(\psi_x=0\) the components meeting \(\overline{\{x\}}\) are the \(|\cP|\) classes; when \(\psi_x=1\) with open star set \(T\), \(x\) merges the \(c_\cP(T)\) classes it meets into one component, giving \(|\cP|-c_\cP(T)+1\). Raising \(\eta\) can only occupy more neighbours or add connections.

(b) Every pair \((S,\cP)\le(S',\cP')\) is reached by moves of two kinds: adding a new element as a singleton class, and merging two classes. For \(t_0\): \(t_0=Z/(1+Z)\) with \(Z=2wr^{|S|}\sum_{T\subset S}q^{|T|}2^{-c_\cP(T)}\). A merge lowers \(c_\cP(T)\) for some \(T\) and never raises it, so \(Z\) increases. Adding a singleton multiplies \(Z\) by \(r(1+q/2)=(2-p)/(2r)\ge1\), because \((2-p)^2-4(1-p)=p^2\ge0\). For \(j\ge1\), \(t_j=0\) if \(\psi_x=0\) or \(j\notin S\). Otherwise the star law given \(\psi_x=1\) is \(\nu_\cP(T)\propto q^{|T|}2^{-c_\cP(T)}\) on the subsets of \(S\). The function \(c_\cP\) counts the classes met, so it is submodular, and \(\nu_\cP\) satisfies the FKG lattice condition. Hence the conditional law of \(\omega_{e_j}\) given \(\omega_{e_{<j}}=s\) is increasing in \(s\), also after integrating out later coordinates, and conditioning a later coordinate to be open raises it, by the FKG inequality for the conditional law \cite{fkg,holley}. A merge of classes \(A,B\) multiplies \(\nu_\cP\) by \(2^{\ind\{T\text{ meets }A\text{ and }B\}}\), an increasing function of \(T\), which raises \(\nu_\cP(\cdot\mid s)\) stochastically by the FKG inequality and preserves the lattice condition; so \(t_j\) increases. Adding a singleton \(i\) gives \(c(T)=c(T\setminus i)+\ind\{i\in T\}\), so the new law is the product of the old one with a Bernoulli\((q/(2+q))\) variable on the new coordinate: the other thresholds do not change and \(t_i\) increases from \(0\). Joint monotonicity in \((\eta,\psi_x,s)\) follows by chaining these one-variable monotonicities.

(c) The block law is \(\alpha\delta_{\hat0}+(1-\alpha)\nu_\cP\) on \(\{\hat0\}\cup2^S\), where \(\hat0\) (vacant \(x\)) lies below every configuration. For increasing \(f,g\), the law of total covariance gives \(\Cov=(1-\alpha)\Cov_{\nu_\cP}(f,g)+\alpha(1-\alpha)(f(\hat0)-\E_{\nu_\cP}f)(g(\hat0)-\E_{\nu_\cP}g)\ge0\). Equivalently, this is \cite[Proposition~2.15]{gkp} with \(\Lambda=\{x\}\).

(d) The chain rule gives the law; monotonicity follows from (b) by induction over \(j\).
\end{proof}

Within a single measure, the monotonicity of the thresholds in the conditioned values is contained in the weak monotonicity of the DRCM proved by Gunaratnam, Krachun and Panagiotis \cite[definition on p.~45 and Proposition~8.3, p.~48]{gkp}, since \(r=\sqrt{1-p}\ge2(1-p)/(2-p)\) and every conditioning set used here contains the in-region endpoints of its edges. Proposition~8.3 does not cover the comparisons across boundary conditions and the comparison of conditioned and integrated later edges, which the proof above supplies. The sequential construction in (d) is the one used for the OSSS inequality in \cite[proof of Theorem~8.1, (8.1), p.~45]{gkp}. Appendix~\ref{app:check} describes an exact check of (a)--(b) for \(d=3\).

\begin{remark}\label{rem:single}
Given a closed star, the conditional odds of \(\psi_x=1\) are \(2wr^{|S|}\), which strictly decrease in \(|S|\). So the single-site heat bath for \(\psi_x\) alone is not monotone, and the block is needed.
\end{remark}

\emph{Dynamics.} On a region \(\Lambda\) with boundary condition \(\xi\), attach rate-one Poisson clocks to the vertices of \(\Lambda\); at a ring of \(x\) with fresh marks \(U\), replace the block \(\bb_x\) by \(F_x(\eta,U)\), where \(\eta\) is the current configuration off \(\bb_x\), \(\xi\) included. This is a heat-bath dynamics for blocks; it is reversible for \(\varphi^\xi_\Lambda\) and irreducible by finite energy \cite[Proposition~2.10]{gkp}.

\begin{lemma}[local extremal chains]\label{lem:local}
For a box \(B\), let \(X^{B,0}\) be the chain on \(B\) with free boundary condition started from all-closed, with clocks at the vertices of \(B\). Let \(X^{B,1}\) be the chain on \(B\) with wired boundary condition started from all-open, with clocks at the vertices of \(B\) and also at each \(y\in\partial B\); at a ring of \(y\), \(\psi_y\) stays \(1\) and the unique edge \(yz\) with \(z\in B\) is resampled from its conditional law given \(\psi_y=1\), the all-open exterior and the rest, using the mark \(U_j\) of the position of \(yz\) in the order at \(y\).
\begin{enumerate}
\item[(a)] \(X^{B,i}\) is reversible with stationary law \(\varphi^i_B\).
\item[(b)] Let \(\Lambda\) be a finite region with \(\Lambda\supset\bar B\), with any boundary condition and initial state, and run its dynamics with the same clocks and marks. If the local chains start at time \(t_0\), then \(X^{B,0}_t\le X_t\le X^{B,1}_t\) on \(D_B\) for all \(t\ge t_0\). The same holds for the wired local chain on a box \(B'\) with \(\bar B\subset B'\), including its clocks on \(\partial B'\), for a chain of either local type on \(B\) started from any state, and for the free-boundary dynamics on \(B\).
\end{enumerate}
In particular every such trajectory agrees on \(D_B\) with both local chains wherever these agree.
\end{lemma}

\begin{proof}
(a) A ring at \(y\in\partial B\) is a heat-bath update of a sub-block for \(\varphi^1_B\). (b) At a ring of \(x\in B\) use Lemma~\ref{lem:block}(d), with the exterior of the free chain minimal and that of the wired chain maximal. At a ring of \(y\in\partial B\), the free chain keeps its edges \(yz\) closed since \(\psi_y=0\). For the wired chain, \(\psi_y=1\) dominates the value in the larger chain, and the threshold of \(yz=e_j\) in the wired chain conditions on the earlier and later exterior edges at \(y\) being open, while the larger chain integrates out the later edges; by Lemma~\ref{lem:block}(b), \(t_j(\eta_\Lambda,\psi_y,s)\le t_j(\eta_w,1,s^w)\le t_j(\eta_w,1,s^w;\ \text{later edges open})\). Rings outside \(\bar B\) do not touch \(D_B\). For the wired chain on \(B'\supset\bar B\), a ring at \(y'\in\partial B'\) resamples an edge \(y'z'\) with \(y'\notin\bar B\), so \(z'\notin B\) and the edge is not in \(E_B\).
\end{proof}

Both directions of the clock convention matter. Without the clocks on \(\partial B\), a ring at \(y\in\Lambda\setminus B\) in the larger chain can open an edge \(yz\), \(z\in B\), that the wired local chain holds closed. With them, the larger chain must also ring at \(y\), which is why \(\Lambda\supset\bar B\) is required: a local resample at \(y\) may close an edge that a chain without a clock at \(y\) holds open.

\begin{lemma}[insertion bound]\label{lem:insertion}
For the local extremal chains on a box \(B\), a deterministic time \(t\) and a forced extra ring at a vertex \(x\in\bar B\) with fresh marks, every coordinate \(c\in\bb_x\cap D_B\) satisfies
\(\PP(\text{disagreement at }c\text{ just after})\le\PP(\text{disagreement at }c\text{ just before})\).
\end{lemma}

\begin{proof}
The law of \(X^{B,1}_t\) has an increasing density \(f\) with respect to \(\varphi^1_B\). This holds for the point mass at the maximal configuration, and a block heat-bath kernel maps \(f\) to \(\E_{\varphi^1_B}[f\mid\mathcal F_{\bb^c}]\), which is increasing because \(\pi_x(\cdot\mid\eta)\) is stochastically increasing in \(\eta\) (Lemma~\ref{lem:block}(d)); Poisson mixtures preserve the property. For increasing \(g\),
\[
\E_{\text{before}}[g]-\E_{\text{after}}[g]=\E_{\varphi^1_B}\big[\Cov_{\pi_x(\cdot\mid\eta)}(f,g)\big]\ge0
\]
by Lemma~\ref{lem:block}(c); for a ring at \(y\in\partial B\) the block is a single edge. So the upper mean at \(c\) does not increase, and symmetrically, with a decreasing density with respect to \(\varphi^0_B\), the lower mean does not decrease. Since the update is monotone, the disagreement probability at the binary coordinate \(c\) is the difference of the two means.
\end{proof}

This is the block form of the argument behind the censoring inequality of Peres and Winkler \cite{pw}. The generator identity used for single edges in Section~\ref{sec:bootstrap} does not transfer, because an edge coordinate is moved by the clocks of both its endpoints.

\begin{lemma}[locality]\label{lem:locality}
The update at \(x\) is a function of its marks and of \(\ell_x(\eta)\): the occupancies of the \(2d\) neighbours of \(x\) and, for each pair of occupied neighbours, whether they are connected in \(\eta\).
\end{lemma}

\begin{proof}
Immediate from Lemma~\ref{lem:block}(a).
\end{proof}

\section{The tile criterion: proof of Proposition~\ref{prop:criterion}}\label{sec:criterion}

\subsection{Transfer of the lifted gap}

\begin{lemma}\label{lem:transfer}
If \(d\ge3\) and \((\beta,\Delta)\in\Rl\), then \(\delta(n)\le Cn^de^{-cn}\) for every \(n\ge1\).
\end{lemma}

\begin{proof}
By the Edwards--Sokal coupling on \(B_n\), \(\varphi^i_{B_n}[\psi_x]=\langle\sigma_x^2\rangle^i_{B_n}\) and \(\varphi^i_{B_n}[\omega_{xy}]=p\langle(\sigma_x^2\sigma_y^2+\sigma_x\sigma_y)/2\rangle^i_{B_n}\), with \(i=1\) for the plus and \(i=0\) for the zero boundary condition. By \cite[Lemma~4.1]{gkp} these are expectations in the Ising model on \(\hB_n\) with plus, respectively free, boundary condition of functions of \(\sigma_x=\frac12(\tau_{x,0}+\tau_{x,1})\). Expanding \(\sigma_x^2=\frac12(1+\tau_{x,0}\tau_{x,1})\), \(\sigma_x\sigma_y=\frac14\sum_{i,j}\tau_{x,i}\tau_{y,j}\) and \(\sigma_x^2\sigma_y^2=\frac14(1+\tau_{x,0}\tau_{x,1})(1+\tau_{y,0}\tau_{y,1})\), it suffices to bound \(|\langle\tau_A\rangle^+-\langle\tau_A\rangle^f|\) for even sets \(A\) of lifted vertices over two neighbouring central sites, the coefficients summing to at most \(2\).

By the Edwards--Sokal coupling on the lift, \(\langle\tau_A\rangle^f=\phi^f[E_A]\), with \(E_A\) the event that every cluster meets \(A\) an even number of times, and \(\langle\tau_A\rangle^+=\phi^w[E^w_A]\), with \(E^w_A\) the event that every cluster not joined to the boundary meets \(A\) an even number of times. Take a monotone coupling \(\omega^f\le\omega^w\) of the lifted FK measures on \(\hB_n\), let \(m=\lfloor n/2\rfloor\), \(R=\hB_m\), and let \(\mathcal G\) be the event that \(\omega^f=\omega^w\) on the edges of \(R\) and that one cluster of \(\omega^f\) restricted to \(R\) contains every open path in \(R\) of diameter at least \(m/3\). On \(\mathcal G\), a point of \(A\) whose cluster in \(R\) does not reach the outer layer of \(R\) has the same full cluster in both configurations, inside \(R\) and not joined to the boundary; every other point of \(A\) lies in a cluster of \(R\) of diameter at least \(m-1\ge m/3\), hence in one cluster \(C^*\), in both configurations. If some small cluster meets \(A\) oddly, both events fail. Otherwise, since \(|A|\) is even, \(C^*\) meets \(A\) evenly, and both events hold whether or not \(C^*\) reaches the boundary. Hence \(E_A(\omega^f)=E^w_A(\omega^w)\) on \(\mathcal G\), and
\[
|\langle\tau_A\rangle^+-\langle\tau_A\rangle^f|\le\PP(\mathcal G^c)\le C m^d\,\dl(n-m-1)+Ce^{-cm}.
\]
Here each edge of \(R\) is central in a box \(\hB_{n-m-1}(v)\subset\hB_n\), so by FK domain monotonicity its two probabilities differ by at most \(\dl(n-m-1)\); and Theorem~\ref{thm:lift}(a) with \(a=\frac13\), applied to \(\hB_m\) under the boundary partition induced on \(\hB_{2m}\subset\hB_n\) by conditioning on the edges outside \(\hB_{2m}\), bounds the failure of absorption. Theorem~\ref{thm:lift}(b) concludes.
\end{proof}

\subsection{Tiles}

Fix \(L\ge2\). Let \(Q_u=u+[-\lfloor L/2\rfloor,\lceil L/2\rceil)^d\cap\Z^d\) for \(u\in L\Z^d\); these cubes partition \(\Z^d\), and every point of \(Q_u\) is within \(\ell^\infty\) distance \(L/2+1\) of \(u\).

\begin{definition}\label{def:tile}
A \emph{tile} is a pair \((u,b)\in L\Z^d\times L\Z\). It is \emph{good} if the local extremal chains of Lemma~\ref{lem:local} on \(B_{40L}(u)\), started at time \(b-L\) and run to time \(b+L\) with the clocks and marks of \(\bar B_{40L}(u)\) only, satisfy for all \(t\in[b,b+L)\):
\begin{enumerate}
\item[(A)] \(X^{1}_t=X^{0}_t\) on \(D_{B_{12L}(u)}\);
\item[(G)] the common configuration satisfies \(G_L\) translated by \(u\).
\end{enumerate}
It is \emph{bad} otherwise. We let \(\varepsilon_L(\beta,\Delta)\) be the probability that a tile is bad; by translation invariance of the Poisson data it does not depend on the tile.
\end{definition}

The label of a tile is a function of the Poisson data in the cylinder \(\bar B_{40L}(u)\times[b-L,b+L)\). The cylinders of two tiles are disjoint when their spatial centres differ by at least \(82L\) in \(\ell^\infty\) norm or their times by at least \(2L\), so there is \(k_d\) such that every set of \(m\) tiles contains at least \(m/k_d\) tiles with pairwise disjoint cylinders.

\begin{lemma}[bookkeeping]\label{lem:bookkeeping}
For every \(L\ge2\) the following inclusions hold.
\begin{enumerate}
\item If \(\|u-u'\|_\infty=L\), then \(B_{2L}(u)\subset B_{3L}(u')\subset B_{10L}(u')\), and \(E(B_{11L}(u))\cup E(B_{11L}(u'))\subset D_{B_{12L}(u)}\cup D_{B_{12L}(u')}\). Hence if both tiles are good at a common time, the path of \(G_L(b)\) for \(u\) lies in the clusters \(K\) of both, so these clusters are joined by open paths whose edges lie in the agreement regions.
\item Every coordinate of \(D_{B_{12L}(u)}\) is a central coordinate of a box \(B_{28L-2}(v)\) with \(v\in\bar B_{12L}(u)\) and \(\bar B_{28L-2}(v)\subset B_{40L}(u)\). Since \(28L-2\ge L\), Lemma~\ref{lem:local}(b) bounds the disagreement of the tile chains at such a coordinate at any time \(t\ge b\) by the disagreement of the local chains on \(B_{28L-2}(v)\) at age at least \(L\).
\item The coordinates of \(D_{B_{12L}(u)}\) are changed only by rings at vertices of \(\bar B_{12L}(u)\), and the event \(G_L\) translated by \(u\) depends only on edges of \(E(B_{11L}(u))\), which are changed only by rings at vertices of \(B_{11L}(u)\).
\item A vertex of \(Q_q\) is within \(L/2+1\) of \(q\), so an open path from it to \(\partial B_{10L}(q)\), stopped before leaving \(B_{10L}(q)\), has diameter at least \(10L-L/2-1\ge L\).
\item If \(q\) is at coarse \(\ell^\infty\) distance at least \(29\) from \(v\), then \(B_{12L}(q)\) is at \(\ell^\infty\) distance more than \(L\) from \(\bar Q_v\), so the patch of \(q\) contains no coordinate of \(\bb_x\) for \(x\in Q_v\).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) \(\|u-u'\|_\infty+2L=3L\). An edge of \(E(B_{11L}(u))\) has an endpoint in \(B_{12L}(u)\). (2) A coordinate of \(D_{B_{12L}(u)}\) is \(\psi_v\) or an edge at \(v\) for some \(v\in\bar B_{12L}(u)\), and \(12L+1+(28L-2)+1=40L\). (3) A ring at \(x\) changes only \(\bb_x\). (4) \(10L-L/2-1\ge L\) for \(L\ge2\). (5) \(29L-L/2-1-12L>L\).
\end{proof}

\subsection{The criterion at the lift region: proof of Proposition~\ref{prop:criterion}(b)}

Let \((\beta,\Delta)\in\Rl\). For the block dynamics let \(D_{\mathrm{blk}}(t,\rho)\) be the maximal probability, over the central coordinates of \(B_\rho\), that the local extremal chains of Lemma~\ref{lem:local} on \(B_\rho\) disagree at time \(t\), and \(D_{\mathrm{blk}}(n)=D_{\mathrm{blk}}(n,n)\). The proof of Lemma~\ref{lem:HS} uses only the following facts, which hold for the block dynamics: the monotone grand coupling and domain monotonicity (Lemma~\ref{lem:local}(b), including nested local chains); the independence of disjoint time intervals; stationary comparators; the fact that the restriction to \(D_{B_s}\) of a stationary configuration on a larger box lies stochastically between \(\varphi^0_{B_s}\) and \(\varphi^1_{B_s}\) (domain Markov property and monotonicity; for the free small chain, close the boundary edges of the restriction first, which only lowers it); and the invariance of the small-box stationary laws (Lemma~\ref{lem:local}(a)). Hence
\[
D_{\mathrm{blk}}(2n)\le C(1+s)^dD_{\mathrm{blk}}(n)^2+3\delta(s),\qquad1\le s\le n.
\]
Moreover \(D_{\mathrm{blk}}(n)\to0\) by convergence of finite irreducible chains and \(\delta(\rho)\to0\). With \(\delta(s)\le Cs^de^{-cs}\) from Lemma~\ref{lem:transfer}, the lemma of Harel and Spinka \cite[Lemma~17, p.~22]{hs} applies (it asks for a positive function; if \(D_{\mathrm{blk}}(n)=0\) for some \(n\), then \(D_{\mathrm{blk}}\), being non-increasing, vanishes from \(n\) on and there is nothing to prove) with \(e^{b(s)}=C(1+s)^d\) and gives exponential decay of \(D_{\mathrm{blk}}\); in particular \(D_{\mathrm{blk}}(n)=O_M(n^{-M})\) for every \(M\), which is all we use.

Now bound the bad-tile probability. By Lemma~\ref{lem:bookkeeping}(2), the tile chains disagree somewhere on \(D_{B_{12L}(u)}\) at time \(b\) with probability at most \(CL^dD_{\mathrm{blk}}(L)\). A later disagreement requires a ring at some \(x\in\bar B_{12L}(u)\) after which some \(c\in\bb_x\cap D_{B_{12L}(u)}\) disagrees (Lemma~\ref{lem:bookkeeping}(3)). By the Mecke formula \cite[Chapter~4]{lp}, Lemma~\ref{lem:insertion} for the local chains on \(B_{28L-2}(v)\), and Lemma~\ref{lem:bookkeeping}(2), the expected number of such rings in \([b,b+L)\) is at most \((2d+1)|\bar B_{12L}|\,L\,D_{\mathrm{blk}}(L)\). For (G), let a third chain on \(B_{40L}(u)\), started from \(\varphi^0_{B_{40L}(u)}\) with free boundary condition, be driven by the same clocks and marks. It is sandwiched between the tile chains, so it equals their common configuration on \(D_{B_{12L}(u)}\) on (A), and its law is \(\varphi^0_{B_{40L}(u)}\) at every deterministic time and just after a forced ring. The event (G) can fail during \([b,b+L)\) only at time \(b\) or just after a ring at a vertex of \(B_{11L}(u)\), so by the Mecke formula and Proposition~\ref{prop:geom}(a) with \(n=L\) and \(\xi\) free, it fails with probability at most \(CL^{d+1}e^{-cL}\). Hence \(\varepsilon_L(\beta,\Delta)\le CL^{d+1}(D_{\mathrm{blk}}(L)+e^{-cL})\to0\). \qed

\subsection{Continuity: proof of Proposition~\ref{prop:criterion}(a)}

All thresholds of Lemma~\ref{lem:block} and the \(\partial B\) thresholds of Lemma~\ref{lem:local} are ratios of polynomials in \((r,q,w)=(e^{-\beta},e^{2\beta}-1,e^{\Delta})\) with positive denominators, hence continuous in \((\beta,\Delta)\). The cylinder of a tile contains finitely many rings almost surely, and its label is decided by finitely many comparisons \(U<t(\text{configuration};\beta,\Delta)\) with finitely many possible configurations; the event (G) does not depend on the parameters. At a fixed \((\beta_0,\Delta_0)\), almost surely no mark equals one of the finitely many threshold values, so the label is almost surely constant in a neighbourhood of \((\beta_0,\Delta_0)\); the clock times do not depend on the parameters. By bounded convergence, \(\varepsilon_L\) is continuous. \qed

\subsection{The criterion implies decay: proof of Proposition~\ref{prop:criterion}(c)}

Use the coarse adjacency on tiles \(\{|\Delta\text{time}|\le1,\ \|\Delta\text{space}\|_\infty\le100\}\), in coarse units, of degree \(D_d=3\cdot201^d-1\). Choose \(\varepsilon_0=\varepsilon_0(d)\in(0,1)\) so small that \(\sum_mD_d^m\varepsilon_0^{m/k_d}<\infty\) and that the Peierls sum in the percolation step below is at most \(\frac12\). Assume \(\varepsilon_L(\beta,\Delta)<\varepsilon_0\) for some \(L\ge2\). As in Section~\ref{sec:bootstrap}, bad space--time components have exponential tails in radius and depth.

\emph{Determination.} We follow the determination step of Section~\ref{sec:bootstrap} with two changes. First, the patches are \(D_{B_{12L}(q)}\) and the clusters are those of \(G_L\) for \(q\); all distance checks still pass, since \(30+1+12<100\), and the patches of the face-neighbours of \(W\) stay at coarse distance at least \(29\) from \(v\) (Lemma~\ref{lem:bookkeeping}(5)). Second, by Lemma~\ref{lem:locality}, an update at \(x\in Q_v\) needs, besides the occupancies of the neighbours of \(x\), which lie in \(W\), the connectivity off \(\bb_x\) of each pair of occupied neighbours of \(x\), instead of the connectivity of the endpoints of an edge off that edge. The excursion argument decides each pair: an excursion out of \(W\) either stays in known patches or, by Lemma~\ref{lem:bookkeeping}(4), contains an open path of diameter at least \(L\) inside the patch of its port, which joins the cluster of \(G_L\) for that tile inside \(B_{11L}\); the chain of these clusters along \(S_H\) (Lemma~\ref{lem:bookkeeping}(1)) shortcuts the excursion, avoiding \(\bb_x\) by Lemma~\ref{lem:bookkeeping}(5). Coordinates of \(\bb_x\) anchored in a neighbouring good tile are known from that tile; the update reproduces them, so the induction over the finitely many rings in \(\mathcal A\) is consistent. The update map \(F_x(\eta,U)\) depends on \((\ell_x(\eta),U)\) only, so both trajectories produce the same block. The wired outer boundary is handled as in Section~\ref{sec:bootstrap}.

\emph{Uniqueness and mixing.} As in Section~\ref{sec:bootstrap}, the two local extremal chains on \(B_R\), started at time \(-T\), disagree at a central coordinate at time \(0\) with probability at most \(C(e^{-cR/L}+e^{-cT/L})\); letting \(T\to\infty\) gives \(\delta(R)\le Ce^{-cR}\). Then \(\varphi^0=\varphi^1=:\varphi\), since for a central coordinate \(c\) of \(B_n(v)\), \(\varphi^1[c]-\varphi^0[c]\le\varphi^1_{B_n(v)}[c]-\varphi^0_{B_n(v)}[c]\le\delta(n)\) by domain monotonicity, and the one-coordinate marginals of two ordered measures determine whether they are equal. For \(m>n\), each \(c\in D_{B_n}\) is central in \(B_{m-n}(v)\) for an endpoint \(v\in B_n\), so \(\varphi^1_{B_m}[c]-\varphi^0_{B_m}[c]\le\delta(m-n)\) by domain monotonicity. For any \(\xi\), a monotone coupling of \(\varphi^\xi_{B_m}\le\varphi^1_{B_m}\) differs on \(D_{B_n}\) with probability at most \(\sum_{c\in D_{B_n}}(\varphi^1_{B_m}[c]-\varphi^0_{B_m}[c])\le|D_{B_n}|\delta(m-n)\). The restriction of \(\varphi\) to \(D_{B_n}\) is a mixture of restrictions of \(\varphi^\lambda_{B_m}\) by the Gibbs property \cite[Proposition~3.1]{gkp}, so the triangle inequality gives \eqref{eq:TV}.

\emph{Percolation.} Run the wired dynamics on \(B_R\), started at time \(-T\) from a sample of \(\varphi^1_{B_R}\). At time \(0\) its law is \(\varphi^1_{B_R}\), and on every good tile of the time slab \([0,L)\) with \(\bar B_{40L}(u)\subset B_R\) it equals the common configuration of the tile at time \(0\), by Lemma~\ref{lem:local}(b). If a nearest-neighbour path of good tiles in this slab joins the tile of the origin to a tile at coarse distance \(R/(2L)+3\) (still inside \(B_R\) for \(R\ge90L\)), then by Lemma~\ref{lem:bookkeeping}(1) the clusters of \(G_L\) along it are joined, and \(B_{2L}\lra\partial B_{R/2}\). If there is no such path, a \(*\)-connected set of bad tiles in the slab meets the coarse neighbourhood of the origin or surrounds it. There are at most \(C_d^m\) such sets of size \(m\) for each starting point within coarse distance \(m\) of the origin, and each is bad with probability at most \(\varepsilon_0^{m/k_d}\). For \(\varepsilon_0\) small the sum is at most \(\frac12\), uniformly in \(R\). So \(\varphi^1_{B_R}[B_{2L}\lra\partial B_{R'}]\ge\frac12\) for \(R'\le R/2\); letting \(R\to\infty\) (local event, weak convergence) and then \(R'\to\infty\), \(\varphi^1[B_{2L}\lra\infty]\ge\frac12\). By a union bound and translation invariance, \(\varphi^1[0\lra\infty]\ge1/(2|B_{2L}|)>0\). This proves Proposition~\ref{prop:criterion}. \qed

\section{Geometry of the supercritical DRCM: proof of Proposition~\ref{prop:geom}}\label{sec:geometry}

We use Pisztora's coarse graining \cite{pisztora} with the good-block event \(U(\ell)\) of \cite{gkpps}. Instead of the stochastic domination of \cite{lss}, which is used in the paragraph after Remark~1.6 of \cite{gkpps}, we use a direct Peierls bound obtained by conditioning sequentially on separated blocks.

\subsection{Coarse topology}

Sites of \(\Z^d\) are nearest-neighbour adjacent or \(*\)-adjacent; a box is a set \(\prod_i[a_i,b_i]\cap\Z^d\), and its side is \(\min_i(b_i-a_i+1)\).

\begin{lemma}\label{lem:coarse}
Let \(d\ge2\), let \(Q\) be a cube, let every site of \(Q\) be good or bad, and let \(m\ge1\) be smaller than the side of \(Q\). Assume that every \(*\)-connected set of bad sites in \(Q\) has diameter less than \(m\). Then:
\begin{enumerate}
\item[(a)] at most one nearest-neighbour component of good sites of \(Q\) has diameter at least \(m\);
\item[(b)] if \(T\subset Q\) is \(*\)-connected, has diameter at least \(4m\), and every site within distance \(m+2\) of \(T\) lies in \(Q\), then \(T\) meets a component of good sites of \(Q\) of diameter at least \(m\).
\end{enumerate}
\end{lemma}

\begin{proof}
We first note that if \(R\) is a box of side less than the side of \(Q\) in every coordinate direction, then \(Q\setminus R\) is nearest-neighbour connected: for each coordinate \(i\) there is a value \(t_i\) in the \(i\)-th range of \(Q\) outside that of \(R\), the slice \(Q\cap\{x_i=t_i\}\) is connected and disjoint from \(R\), any two such slices intersect because \(d\ge2\), and every \(x\in Q\setminus R\) has a coordinate \(x_i\) outside the \(i\)-th range of \(R\), so its slice \(Q\cap\{y_i=x_i\}\) avoids \(R\) and meets the slice of some \(j\neq i\).

(a) Let \(A\neq A'\) be good components of diameter at least \(m\), and \(x\in A'\). Let \(S\) be the set of sites of \(Q\setminus A\) adjacent to \(A\) that are joined to \(x\) by a nearest-neighbour path in \(Q\setminus A\). By Tim\'ar's lemma \cite[Lemma~2, p.~4]{timar}, applied to the subgraph of \(\Z^d\) induced by \(Q\), whose cycle space is generated by basic \(4\)-cycles that are chordal in the \(*\)-graph, \(S\) is \(*\)-connected; for cubes this is the last sentence of that lemma. Its sites are adjacent to \(A\) and not in \(A\), hence bad, so \(\diam S<m\) and \(S\) lies in a box \(R\) of side at most \(m\), which is less than the side of \(Q\). The sets \(A\) and \(A'\) are not contained in \(R\); choose \(a\in A\setminus R\), \(a'\in A'\setminus R\), and join them by a path in \(Q\setminus R\). Following \(A'\) from \(x\) to \(a'\) and then this path gives a path from \(x\) to \(A\) that avoids \(S\). Its last site before entering \(A\) belongs to \(S\), a contradiction.

(b) Suppose that every good component \(A_1,\dots,A_k\) of \(Q\) that meets \(T\) has diameter less than \(m\). Each \(A_i\) lies within distance \(m-1\) of \(T\), so \(A_i\) and its outer boundary lie in \(Q\). Let \(H_i\) be the hull of \(A_i\), the complement of the unbounded component of \(\Z^d\setminus A_i\), and \(\partial^oA_i\) its outer boundary, the set of sites of that unbounded component adjacent to \(A_i\). By \cite[Lemma~2, p.~4]{timar}, \(\partial^oA_i\) is \(*\)-connected; its sites lie in \(Q\), are adjacent to \(A_i\) and are not in \(A_i\), so they are bad; and \(H_i\) lies in the bounding box of \(A_i\), so every site of \(H_i\) is within distance \(m\) of every site of \(\partial^oA_i\). Two hulls \(H_i,H_j\) are disjoint or nested, since \(A_j\) is connected and disjoint from \(A_i\), hence contained in one component of \(\Z^d\setminus A_i\). Let \(H_{i_1},\dots,H_{i_l}\) be the maximal hulls, and let \(S\) be the union of the sites of \(T\) outside these hulls and of \(\partial^oA_{i_1},\dots,\partial^oA_{i_l}\). A site of \(T\) outside the hulls is bad, because a good site of \(T\) lies in some \(A_i\subset H_i\). Two consecutive sites of a \(*\)-path in \(T\) lie in a common unit cube; walking along the edges of that cube, one can leave or enter a maximal hull \(H_{i_s}\) only through a site of \(A_{i_s}\), so the neighbouring site on the walk lies in \(\partial^oA_{i_s}\), and all sites of the cube are pairwise \(*\)-adjacent. Hence replacing every visit of a \(*\)-path in \(T\) to a maximal hull by \(\partial^oA_{i_s}\) shows that \(S\) is \(*\)-connected. Every site of \(T\) is in \(S\) or within distance \(m\) of \(S\), so \(\diam S\ge\diam T-2m\ge2m\ge m\), and \(S\) consists of bad sites of \(Q\). This contradicts the assumption.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:geom}(a)}

Fix \((\beta,\Delta)\) with \(\beta>\bc(\Delta)\). By Theorem~\ref{thm:LU}, choose \(\ell\ge2\) with \(\varepsilon_1:=1-\inf_\xi\varphi^\xi_{B_{10\ell}}[U(\ell)]\) so small that \(9^d\varepsilon_1^{1/41^d}\le\frac12\). Call a coarse site \(z\in\Z^d\) good if the configuration on \(E(B_{8\ell}(\ell z))\) satisfies \(U(\ell)\) translated by \(\ell z\), and let \(C_z\) be the cluster of \(\omega\cap(B_{8\ell}(\ell z)\setminus B_\ell(\ell z))\) containing every crossing of \(B_{4\ell}(\ell z)\setminus B_{2\ell}(\ell z)\); it exists and has a vertex within distance \(4\ell\) of \(\ell z\) on \(U(\ell)\), since every crossing of the larger annulus contains a crossing of the smaller one.

\emph{Deterministic facts.} (F1) If \(z,z'\) are good and \(\|z-z'\|_\infty=1\), then \(C_z\) and \(C_{z'}\) are connected inside \(B_{8\ell}(\ell z)\cup B_{8\ell}(\ell z')\): a crossing of \(B_{8\ell}(\ell z)\setminus B_\ell(\ell z)\) starts within \(2\ell+1\) of \(\ell z'\) and ends at distance at least \(7\ell\) from it, so it contains a crossing of \(B_{4\ell}(\ell z')\setminus B_{2\ell}(\ell z')\), which is connected to \(C_{z'}\) by \(U(\ell)\) at \(z'\). (F2) Let the cell of \(z\) be \(Q_{\ell z}\) (as in Section~\ref{sec:criterion} with \(L=\ell\)). If \(z\) is good and an open path \(\gamma\) of diameter greater than \(8\ell\) meets the cell of \(z\), then \(\gamma\) leaves \(B_{4\ell}(\ell z)\), so it contains a crossing of \(B_{4\ell}(\ell z)\setminus B_{2\ell}(\ell z)\) and is connected to \(C_z\) inside \(B_{8\ell}(\ell z)\).

\emph{Peierls bound.} Let \(n\ge n_0(\ell)\), where \(n_0(\ell)\) is a large multiple of \(\ell\), put \(m=\lfloor n/(8\ell)\rfloor\ge2\), and let \(\mathcal Q\) be the coarse box of sites \(z\) with \(\|\ell z\|_\infty\le10n+(m+4)\ell\). Since \(m\ell\le n/8\), every \(z\in\mathcal Q\) has \(B_{10\ell}(\ell z)\subset B_{11n}\subset B_{40n}\) for \(n\ge n_0(\ell)\). Let \(\mathcal E\) be the event that every \(*\)-connected set of bad sites of \(\mathcal Q\) has diameter less than \(m\). A \(*\)-connected set of diameter at least \(m\) has at least \(m+1\) sites, so it contains a \(*\)-connected subset of exactly \(m\) sites (an initial segment of a breadth-first ordering), and this subset contains at least \(m/41^d\) sites with pairwise \(\ell^\infty\) distance at least \(21\). For such sites \(z_1,\dots,z_j\), the event that \(z_i\) is bad depends only on the edges of \(E(B_{8\ell}(\ell z_i))\), whose endpoints are at distance at least \(13\ell\) from \(\ell z_{i'}\) for \(i'\neq i\), so they lie outside \(D_{B_{10\ell}(\ell z_{i'})}\). Conditioning on the configuration outside \(D_{B_{10\ell}(\ell z_j)}\) and using the domain Markov property and the definition of \(\varepsilon_1\),
\[
\varphi^\xi_{B_{40n}}[z_1,\dots,z_j\text{ all bad}]\le\varepsilon_1\,\varphi^\xi_{B_{40n}}[z_1,\dots,z_{j-1}\text{ all bad}]\le\dots\le\varepsilon_1^j.
\]
A \(*\)-connected set of \(m\) sites containing a given site is the set of sites visited by a walk of length \(2(m-1)\) in the \(*\)-graph that traverses a spanning tree, so there are at most \(9^{dm}\) of them. Hence
\[
\varphi^\xi_{B_{40n}}[\mathcal E^c]\le|\mathcal Q|\,9^{dm}\varepsilon_1^{m/41^d}\le C(n/\ell)^d2^{-m}\le Ce^{-cn}.
\]

\emph{On \(\mathcal E\), part (a) of \(G_n\) holds.} By Lemma~\ref{lem:coarse}(a) there is at most one good component \(\mathcal K\) of \(\mathcal Q\) of diameter at least \(m\). Let \(\gamma\) be an open path in \(B_{10n}\) of diameter at least \(n\), and \(T\) the set of coarse sites whose cells meet \(\gamma\). Then \(T\) is \(*\)-connected, its diameter is at least \((n-\ell-2)/\ell\ge4m\), and since each cell meeting \(B_{10n}\) has its centre within \(10n+\ell\), the \((m+2)\)-neighbourhood of \(T\) lies in \(\mathcal Q\). By Lemma~\ref{lem:coarse}(b), \(T\) meets a good component of diameter at least \(m\), which is \(\mathcal K\). By (F2), \(\gamma\) is connected to \(C_z\) for some \(z\in\mathcal K\) inside \(B_{8\ell}(\ell z)\subset B_{11n}\), and by (F1) the clusters \(C_z\), \(z\in\mathcal K\), are connected inside \(B_{11n}\). So the cluster of the configuration restricted to \(E(B_{11n})\) that contains them contains every such \(\gamma\).

\emph{On \(\mathcal E\), part (b) of \(G_n\) holds.} Let \(\mathcal Q_b\subset\mathcal Q\) be the coarse box of sites \(z\) with \(B_{8\ell}(\ell z)\subset B_{2n}\); on \(\mathcal E\), every \(*\)-connected set of bad sites of \(\mathcal Q_b\) has diameter less than \(m\), so Lemma~\ref{lem:coarse} applies in \(\mathcal Q_b\), and we let \(\mathcal K_b\) be its unique good component of diameter at least \(m\). Let \(k=\lfloor n/\ell\rfloor\) and let \(T_\pm\) be the coarse cubes of sites \(z\) with \(\|z\mp ke_1\|_\infty\le2m\). They have diameter \(4m\), and their \((m+2)\)-neighbourhoods lie in \(\mathcal Q_b\) for \(n\ge n_0(\ell)\), since \(n+(3m+3)\ell+8\ell\le2n\). By Lemma~\ref{lem:coarse}(b), both meet \(\mathcal K_b\), at sites \(z_\pm\) with \(\|\ell z_+-\ell z_-\|_\infty\ge2n-2\ell-4m\ell\ge\frac32n-2\ell\). A nearest-neighbour path in \(\mathcal K_b\) from \(z_-\) to \(z_+\) gives, by (F1), an open path inside \(\bigcup_{z\in\mathcal K_b}B_{8\ell}(\ell z)\subset B_{2n}\) between vertices within \(4\ell\) of \(\ell z_-\) and of \(\ell z_+\). Its diameter is at least \(\frac32n-10\ell\ge n\).

For \(n<n_0(\ell)\) we enlarge \(C\). \qed

\subsection{Proof of Proposition~\ref{prop:geom}(b)}

Let \(\varphi\) be an infinite-volume DRCM measure at \((\beta,\Delta)\). The event \(G_k\) depends only on edges of \(E(B_{11k})\). If \(\varphi\) has the Gibbs property, conditioning on the configuration outside \(D_{B_{40k}}\) and part (a) give \(\varphi[G_k^c]\le Ce^{-ck}\); if \(\varphi\) is a weak limit of finite-volume measures, the same bound holds for each of them once the domain contains \(B_{40k}\), and passes to the limit. Let \(k_0=\lceil n/10\rceil\) and \(k_j=2^jk_0\). On \(\bigcap_{j\ge0}G_{k_j}\) the following holds. If \(0\lra\partial B_n\), an open path from \(0\) to distance \(n\) inside \(B_n\subset B_{10k_0}\) has diameter at least \(n\ge k_0\), so \(0\) is in the cluster \(K_{k_0}\) of \(G_{k_0}\). For every \(j\), the path \(\gamma_{j+1}\) of part (b) of \(G_{k_{j+1}}\) lies in \(B_{2k_{j+1}}=B_{4k_j}\subset B_{10k_j}\) and has diameter at least \(k_{j+1}\ge k_j\), so it lies in both \(K_{k_j}\) and \(K_{k_{j+1}}\). Hence the cluster of \(0\) contains all \(K_{k_j}\), which have diameters at least \(k_j\to\infty\), so \(0\lra\infty\). Therefore
\[
\varphi[0\lra\partial B_n,\ 0\nlra\infty]\le\sum_{j\ge0}Ce^{-c2^jk_0}\le C'e^{-cn/10}. \qquad\qed
\]

\appendix
\section{The exact block-law check}\label{app:check}

The ancillary script \texttt{pei-2026-blume-capel-ordered-decay-check.py} (Python standard library, exact rational arithmetic) checks Lemma~\ref{lem:block} for \(d=3\), that is, for \(2d=6\) star edges. It enumerates all \(877\) local data \((S,\cP)\) with \(S\subset\{1,\dots,6\}\) and \(\cP\) a partition of \(S\), takes the block law in the form of Lemma~\ref{lem:block}(a), and checks, for \(r\in\{\frac1{10},\frac12,\frac9{10},\frac{99}{100}\}\) and \(w\in\{\frac1{100},1,100\}\) (with \(p=1-r^2\)):
\begin{enumerate}
\item[(i)] \(t_0\) is increasing along the generating moves ``add a singleton'' and ``merge two classes'' (\(43\,608\) covers);
\item[(ii)] every sequential threshold \(t_j\) is increasing along these moves and along opening an earlier star edge (\(599\,538\) covers);
\item[(iii)] the submodularity \(c_\cP(T\cup T')+c_\cP(T\cap T')\le c_\cP(T)+c_\cP(T')\) behind the lattice condition (\(1\,215\,481\) pairs);
\item[(iv)] the single-site rule of Remark~\ref{rem:single} is strictly decreasing in \(|S|\);
\item[(v)] conditioning a later star edge to be open does not decrease \(t_j\), as stated in Lemma~\ref{lem:block}(b) (\(67\,764\) comparisons).
\end{enumerate}
The thresholds \(t_j\), \(j\ge1\), do not depend on \(w\), so (ii) and (v) are checked at three values of \(r\). The script reports no violation and runs in a few seconds. It is a check of the statements of Lemma~\ref{lem:block} at \(d=3\) on a parameter grid; the proof does not depend on it.

{\raggedright

}
\end{document}